\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.25in,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[shortlabels]{enumitem}
\setlist[enumerate,1]{label=\textup{(\alph*)},ref=\textup{(\alph*)}}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!40!black,urlcolor=blue!45!black,bookmarksnumbered=true,pdfusetitle]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Int}{\operatorname{Int}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diag}{\operatorname{diag}}

\title[Anisotropic and Nonisotropic Spherical Dilations]{Curved Anisotropic Log-Slope Cones and Nonisotropic Spherical Dilations}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{\today}
\subjclass[2020]{Primary 42B25; Secondary 42B20, 28A80}
\keywords{Anisotropic dilations, nonisotropic spherical maximal function, log-slope cone, Legendre--Assouad function, Kakeya set, conic bilinear restriction}

\begin{document}

\begin{abstract}
Motivated by the Legendre--Assouad problem, nonisotropic remarks, and multiparameter questions in Roos and Seeger's survey \emph{Problems on spherical maximal functions} (arXiv:2511.11283, \S5.5, Remark~5.10, and \S7.1), we develop the curved anisotropic and homogeneous nonisotropic dilation theory for smooth strictly convex hypersurfaces $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$, $0 \in \Omega_\Sigma$, without symmetry). For diagonal dilation curves $D_{\mathbf{t}(s)}\Sigma$, we determine the open convex admissible log-slope cone $\mathcal{K}_\Sigma \subseteq \{\max_a r_a < 2\min_b r_b\}$ on which $\overline{\mathcal{T}_{E,\mathbf{t}}^\Sigma} = S(E)$ and sharp endpoints persist, show strict narrowing for tilted ellipses and $D_4$-symmetric curves, and prove exact-nullity third-order cap refutations outside $\mathcal{K}_\Sigma$ under shell nesting. For nonisotropic groups $\delta_s = \diag(s^{a_1},\dots,s^{a_d})$, we establish global diagonal $L^p$, $R$-uniform, and fractional Legendre--Assouad characterizations inside $\mathcal{K}_\Sigma$, a sharp quarter-scale converse outside $\mathcal{K}_\Sigma$, and a smooth convex planar curve $\Sigma_{\mathrm{par}}$ refuting $L^p(\R^2)$ boundedness for $(1,2)$-dilations for all $p < \infty$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

In their survey \emph{Problems on spherical maximal functions}~\cite{RoosSeeger2025}, Roos and Seeger pose the isotropic Legendre--Assouad problem for spherical maximal functions (\S5.5, Problem~5.4), introduce global fractional modifications and remark on global extensions under nonisotropic dilations (\S5.5, Remark~5.10), and discuss multiparameter and ellipsoidal spherical maximal operators (\S7.1). Extending these questions from $\Sph^{d-1}$ to smooth strictly convex hypersurfaces $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$, $0 \in \Omega_\Sigma$) under diagonal anisotropic curves $D_{\mathbf{t}(s)}\Sigma$ and homogeneous nonisotropic dilation groups $\delta_s\Sigma = \diag(s^{a_1},\dots,s^{a_d})\Sigma$, we determine precisely when the isotropic Legendre--Assouad closure $S(E)$ persists and what geometric obstruction breaks it. For homogeneous nonisotropic dilations $\delta_s\Sph^{d-1}$, we prove that $S(\mathcal{E})$ persists universally across all dilation sets $\mathcal{E}$ (and in particular for $\mathcal{E} = (0,\infty)$) if and only if $\max_i a_i < 2\min_j a_j$, whereas tilted ellipses shrink the admissible log-slope cone $\mathcal{K}_\Sigma$ strictly inside this factor-of-$2$ sector and a smooth convex planar curve matching a parabola along a short arc destroys every $L^p(\R^2)$ bound ($p < \infty$) for $(1,2)$-dilations (Theorem~\ref{thm:anisotropic}, building in the planar axis-aligned Lipschitz ellipse case on Juyoung Lee, Sanghyuk Lee, and Sewook Oh~\cite{LeeLeeOh2025}).

This paper is a focused sequel to our companion paper~\cite{Le2026LA}, which established the isotropic local Legendre--Assouad characterization $\overline{\mathcal{T}_E^\Sigma} = S(E)$ and sharp boundary endpoints for smooth strictly convex hypersurfaces $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$). We import unmodified local structural statements from~\cite{Le2026LA} and prove every new analytic and geometric ingredient required by Theorem~\ref{thm:anisotropic}.

\subsection{Standing definitions and main theorem}\label{subsec:statements}

We retain from~\cite[\S1.1]{Le2026LA} the notion of an \emph{admissible curved hypersurface} $\Sigma = \partial\Omega_\Sigma \subset \R^d$ ($d \ge 2$): the $C^\infty$ boundary of a bounded convex open domain $\Omega_\Sigma$ with positive Gaussian curvature, outward unit normal $\nu_\Sigma : \Sigma \to \Sph^{d-1}$, smooth positive normalized surface measure $d\sigma_\Sigma$, and $M_\Sigma := \max_{\omega \in \Sigma} |\omega| > 0$ (central symmetry is never assumed). Whenever $0 \in \Omega_\Sigma$, we write $h_+^\Sigma(\eta) := \max_{\omega \in \Sigma} \langle \omega, \eta\rangle$ and $h_-^\Sigma(\eta) := h_+^\Sigma(-\eta)$ for its support functions.

For any vector $\mathbf{v} = (v_1,\dots,v_d) \in \R^d$, write $D_{\mathbf{v}} := \diag(v_1,\dots,v_d)$. For $\mathbf{t} \in (0,\infty)^d$, define the anisotropic average
\[
A_{\mathbf{t}}^\Sigma f(x) := \int_\Sigma f(x + D_{\mathbf{t}}\omega)\,d\sigma_\Sigma(\omega)
\]
(reducing to the isotropic average $A_t^\Sigma$ when $\mathbf{t} = (t,\dots,t)$). Given a curve $\mathbf{t} : [1,2] \to (0,\infty)^d$ and a nonempty set $E \subset [1,2]$, define the time-dependent support functions $h_\pm(s,\xi) := h_\pm^\Sigma(D_{\mathbf{t}(s)}\xi)$, the local anisotropic maximal operator, and its $L^p \to L^q$ type set:
\[
M_{E,\mathbf{t}}^\Sigma f(x) := \sup_{s \in E} |A_{\mathbf{t}(s)}^\Sigma f(x)|, \qquad
\mathcal{T}_{E,\mathbf{t}}^\Sigma := \big\{(1/p, 1/q) \in [0,1]^2 : \|M_{E,\mathbf{t}}^\Sigma\|_{L^p(\R^d) \to L^q(\R^d)} < \infty\big\}.
\]
For $\mathbf{r} \in (0,\infty)^d$ and $\eta \in \R^d \setminus \{0\}$, set $G_+(\eta; \mathbf{r}) := \langle \nabla h_+^\Sigma(\eta), D_{\mathbf{r}}\eta\rangle$ and $G_-(\eta; \mathbf{r}) := G_+(-\eta; \mathbf{r})$, and define the \emph{admissible log-slope cone}
\[
\mathcal{K}_\Sigma := \big\{\mathbf{r} \in (0,\infty)^d : G_+(\eta; \mathbf{r}) > 0 \text{ and } \nabla_\eta^2 G_+(\eta; \mathbf{r})\big|_{\eta^\perp} > 0 \text{ for all } \eta \in \Sph^{d-1}\big\}.
\]
Along a dilation curve $\mathbf{t}(s)$ with log-slope $\mathbf{r}(s)$, the time derivative of the support function is $\partial_s h_\pm(s,\xi) = G_\pm(D_{\mathbf{t}(s)}\xi; \mathbf{r}(s))$. Thus positivity $G_+ > 0$ enforces strict shell nesting (transversal time separation of the dilated hypersurfaces $D_{\mathbf{t}(s)}\Sigma$), while strict tangential convexity $\nabla_\eta^2 G_+|_{\eta^\perp} > 0$ supplies the nondegenerate cinematic cone curvature required for stationary-phase $TT^*$, planar conic bilinear restriction, and planar curve multiplicity.

We likewise retain from~\cite[\S5]{RoosSeeger2025} and~\cite[\S1.1]{Le2026LA} the local Legendre--Assouad objects for nonempty $E \subset [1,2]$: covering numbers $N(A,\delta)$, functionals $\Lambda_\delta^{(E)}(\alpha)$, $\mathcal{L}_E(\alpha,\nu)$, and $\mathcal{M}^\nu(E)$, Legendre--Assouad function $\nu_E^\sharp(\alpha)$, dimensions $\beta_E = \nu_E^\sharp(0)$ and $\dim_{\mathrm{A}} E$, quadrilateral $\mathcal{Q}(\beta,\beta)$ with vertices $Q_1, Q_{2,\beta}, Q_{3,\beta}, Q_{4,\beta}$, region $S(E)$, and oscillatory boundary arcs $\partial_{\mathrm{I}} S(E)$ and (for $d = 2$) $\partial_{\mathrm{II}} S(E)$.

Throughout the paper we write $(u,v) = (1/p, 1/q)$ (with $1/0 := \infty$), and on $H_+ := \{v > 0\}$ recall $\alpha(u,v) := \frac{d-1}{2}\frac{1 - u - v}{v}$ and $\nu_{\mathrm{crit}}(u,v) := \frac{1}{v}(\frac{d-1}{2} - \frac{d+1}{2}(u - v))$. For a nonempty global dilation set $\mathcal{E} \subset (0,\infty)$, set $\mathcal{E}_R := R^{-1}(\mathcal{E} \cap [R, 2R]) \subset [1,2]$ ($R > 0$), equip $(0,\infty)$ with the logarithmic metric $d_\times(s,t) := |\log_2(s/t)|$ (writing $N_\times$ for covering numbers and $|J|_\times$ for $d_\times$-diameter), and define the global Legendre--Assouad function
\[
\nu_{\mathcal{E}}^\sharp(\alpha) := \limsup_{\delta \to 0^+} \frac{\log\big(\sup_{\delta \le |J|_\times \le 1} |J|_\times^{-\alpha} N_\times(\mathcal{E} \cap J, \delta)\big)}{\log(\delta^{-1})} \qquad (\alpha \in \R),
\]
together with $\beta_{\mathcal{E}} := \nu_{\mathcal{E}}^\sharp(0)$, $\gamma_{\mathrm{qA}}(\mathcal{E}) := \inf\{\alpha \ge 0 : \nu_{\mathcal{E}}^\sharp(\alpha) = \alpha\}$, $\Psi_{\mathcal{E}}(u,v) := v(\nu_{\mathcal{E}}^\sharp(\alpha(u,v)) - \nu_{\mathrm{crit}}(u,v))$ ($\Psi_{\mathcal{E}}(0,0) := 0$), and $S(\mathcal{E}) := \{(u,v) \in \mathcal{Q}(\beta_{\mathcal{E}}, \beta_{\mathcal{E}}) : \Psi_{\mathcal{E}}(u,v) \le 0\}$. For a homogeneous dilation exponent $\mathbf{a} = (a_1,\dots,a_d) \in (0,\infty)^d$ with homogeneous dimension $Q := \sum_{i=1}^d a_i$, write $\delta_s := \diag(s^{a_1},\dots,s^{a_d})$ and $A_{\delta_s}^\Sigma f(x) := \int_\Sigma f(x + \delta_s\omega)\,d\sigma_\Sigma(\omega)$. For $\nu \in \R$, define the global nonisotropic fractional maximal operator and the global fractional and $R$-uniform type sets
\begin{align*}
\mathcal{M}_{\mathcal{E},\mathbf{a},\nu}^\Sigma f(x) &:= \sup_{s \in \mathcal{E}} s^\nu |A_{\delta_s}^\Sigma f(x)|, \\
\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}} &:= \big\{(u,v) \in [0,1]^2 : \|\mathcal{M}_{\mathcal{E},\mathbf{a}, Q(u-v)}^\Sigma\|_{L^{1/u}(\R^d) \to L^{1/v}(\R^d)} < \infty\big\}, \\
\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}} &:= \Big\{(u,v) \in [0,1]^2 : \sup_{R > 0} \|M_{\mathcal{E}_R, \delta_\cdot}^\Sigma\|_{L^{1/u}(\R^d) \to L^{1/v}(\R^d)} < \infty\Big\},
\end{align*}
where $M_{\mathcal{E}_R, \delta_\cdot}^\Sigma f(x) := \sup_{s \in \mathcal{E}_R} |A_{\delta_s}^\Sigma f(x)|$. Finally, define the \emph{quarter-scale covering exponent}
\[
\beta_{1/4}(\mathcal{E}) := \frac{4}{3} \limsup_{\delta \to 0^+} \frac{\log\big(\sup_{R > 0,\, |J| = \delta^{1/4}} N(\mathcal{E}_R \cap J, \delta)\big)}{\log(\delta^{-1})},
\]
where the supremum runs over $R > 0$ and subintervals $J \subset [1,2]$ of length $|J| = \delta^{1/4}$. Measuring $\delta$-covering numbers inside length-$\delta^{1/4}$ time windows matches the scale on which third-order parabolic tangency persists outside $\mathcal{K}_\Sigma$, allowing global refutations without any Ahlfors regularity hypothesis.

\begin{theorem}[Curved anisotropic log-slope cone $\mathcal{K}_\Sigma$ and global nonisotropic dilations, motivated by Roos--Seeger~\cite{RoosSeeger2025}, \S5.5, Remark~5.10, and \S7.1]\label{thm:anisotropic}
Let $d \ge 2$ and let $\Sigma = \partial\Omega_\Sigma \subset \R^d$ be any admissible curved hypersurface with $0 \in \Omega_\Sigma$.
\begin{enumerate}
\item \emph{Exact cone-Hessian identity, universal factor-of-$2$ ceiling, and planar thresholds.} Suppose $\mathbf{t} : [1,2] \to (0,\infty)^d$ is differentiable at $s$ with log-slope vector $\mathbf{r}(s) = (t_1'(s)/t_1(s), \dots, t_d'(s)/t_d(s))$, and set $R(s) := D_{\mathbf{r}(s)}$, $\eta := D_{\mathbf{t}(s)}\xi$, and $G_\pm(\eta) := G_\pm(\eta; \mathbf{r}(s)) = \langle \nabla h_\pm^\Sigma(\eta), R(s)\eta\rangle$. Then $\partial_s h_\pm(s,\xi) = G_\pm(\eta)$ and $G_-(\eta) = G_+(-\eta)$, with $\partial_s h_+ > 0$ on $\Sph^{d-1}$ equivalent to $\langle R(s)\omega, \nu_\Sigma(\omega)\rangle > 0$ on $\Sigma$ \textup{(}automatic for all $r_a > 0$ when $\Omega_\Sigma$ is coordinate-reflection-symmetric\textup{)}; the Hessian $\nabla_\xi^2(\partial_s h_\pm(s,\xi))|_{\xi^\perp}$ is congruent to $\nabla_\eta^2 G_\pm(\eta)|_{\eta^\perp}$ via $P_{\eta^\perp} D_{\mathbf{t}(s)}$; and for every $w \in \eta^\perp$ and $b \ne a$:
\begin{equation}\label{eq:cone-hessian}
\begin{aligned}
\langle \nabla_\eta^2 G_\pm(\eta) w, w\rangle &= 2\langle R(s) w, \nabla^2 h_\pm^\Sigma(\eta) w\rangle + D^3 h_\pm^\Sigma(\eta)[w, w, R(s)\eta], \\
D^2 G_+(\pm e_a)[e_b, e_b] &= (2 r_b - r_a)\,\partial_b^2 h_+^\Sigma(\pm e_a).
\end{aligned}
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item $\mathcal{K}_\Sigma$ is a nonempty open convex cone satisfying $\{(c,\dots,c) : c > 0\} \subset \mathcal{K}_\Sigma \subseteq \mathcal{K}_{\Sph^{d-1}} = \{\mathbf{r} \in (0,\infty)^d : \max_a r_a < 2\min_b r_b\}$, with equality whenever $\Sigma = D_{\mathbf{A}}\Sph^{d-1}$ is an axis-aligned ellipsoid.
\item Whenever $\partial_s h_+(s,\cdot) > 0$ on $\Sph^{d-1}$, strict cone convexity and nondegenerate cinematic curvature are equivalent:
\begin{gather*}
\nabla_\xi^2(\partial_s h_\pm(s,\xi))\big|_{\xi^\perp} > 0 \quad (\forall \xi \in \Sph^{d-1}) \\
\Longleftrightarrow \quad \det\big(\nabla_\xi^2(\partial_s h_\pm(s,\xi))\big|_{\xi^\perp}\big) \ne 0 \quad (\forall \xi \in \Sph^{d-1}).
\end{gather*}
\item When $d = 2$, write $\eta(\varphi) := (\cos\varphi, \sin\varphi)$, $w(\varphi) := (-\sin\varphi, \cos\varphi)$, $H(\varphi) := h_+^\Sigma(\eta(\varphi))$, $R_\Sigma(\varphi) := H(\varphi) + H''(\varphi) > 0$,
\[
A_\Sigma(\varphi) := 2\cos^2\varphi - \sin^2\varphi + \sin\varphi\cos\varphi\,(\log R_\Sigma)'(\varphi),
\]
$M_+(\Sigma) := \max_\varphi A_\Sigma(\varphi) \ge 2$, and $M_-(\Sigma) := \max_\varphi(1 - A_\Sigma(\varphi)) \ge 2$. Then $D^2 G_+(\eta(\varphi))[w(\varphi), w(\varphi)] = r_1 R_\Sigma(\varphi)(1 + (\frac{r_2}{r_1} - 1)A_\Sigma(\varphi))$, so for $r_1, r_2 > 0$ strict cone convexity $D^2 G_+|_{\eta^\perp} > 0$ on $\Sph^1$ holds if and only if
\[
\frac{1}{2} \;\le\; 1 - \frac{1}{M_+(\Sigma)} \;<\; \frac{r_2}{r_1} \;<\; \frac{M_-(\Sigma)}{M_-(\Sigma) - 1} \;\le\; 2,
\]
and $\mathcal{K}_\Sigma$ is the intersection of this open sector with the shell-nesting cone $\{\mathbf{r} \in (0,\infty)^2 : G_+(\cdot; \mathbf{r}) > 0 \text{ on } \Sph^1\}$. In particular, $\mathcal{K}_\Sigma \subsetneq \mathcal{K}_{\Sph^1}$ for tilted ellipses $\Sigma_Q = \{z^T Q^{-1} z = 1\}$ with $Q = (\begin{smallmatrix} 1 & \tau \\ \tau & 1 \end{smallmatrix})$, $0 < |\tau| < 1$ \textup{(}where the shell-nesting cone strictly contains the strict-cone-convexity sector, giving $\mathcal{K}_{\Sigma_Q} = \{\frac{r_2}{r_1} \in (\frac{2}{3}, \frac{3}{2})\}$ inside nesting $(\frac{1}{4}, 4)$ at $Q = (\begin{smallmatrix} 5 & 4 \\ 4 & 5 \end{smallmatrix})$\textup{)} and for $D_4$-symmetric curves $H(\varphi) = 1 + c\cos(4\varphi)$ with $c \in (\frac{1}{95}, \frac{1}{15})$ \textup{(}where the shell-nesting cone is all of $(0,\infty)^2$\textup{)}.
\end{enumerate}

\item \emph{Local Legendre--Assouad characterization and endpoints inside $\mathcal{K}_\Sigma$.} Let $\mathbf{t} : [1,2] \to (0,\infty)^d$ be any Lipschitz curve whose a.e.\ log-slope $\mathbf{r}(s)$ lies in a compact subset $K \subset \mathcal{K}_\Sigma$, and let $E \subset [1,2]$ be nonempty \textup{(}$\beta = \beta_E$, $\gamma_{\mathrm{A}} = \dim_{\mathrm{A}} E$\textup{)}. Assume either $d \ge 3$, or $d = 2$ with $\beta < 1$, or $d = 2$, $\beta = 1$ with $\mathbf{t} \in C^\infty([1,2]; (0,\infty)^2)$, or $d = 2$, $\beta = 1$ with $\Sigma = D_{\mathbf{A}}\Sph^1$ \textup{(}$\mathbf{t}$ merely Lipschitz\textup{)}. Then
\begin{equation}\label{eq:aniso-local}
\Int(S(E)) \cup [Q_1, Q_{2,\beta}) \;\subset\; \mathcal{T}_{E,\mathbf{t}}^\Sigma \;\subset\; \overline{\mathcal{T}_{E,\mathbf{t}}^\Sigma} \;=\; S(E).
\end{equation}
Furthermore, the two-sided restricted weak-type equivalences of~\cite[Theorem~1.3(b)]{Le2026LA} hold across $\partial_{\mathrm{I}} S(E)$ and $[Q_{2,\beta}, Q_{3,\beta}]$ \textup{(}$\beta < d - 1$; all $[Q_{2,\beta}, Q_{3,\beta}]$ upper bounds hold for every Lipschitz $\mathbf{t}$\textup{)}, strong type holds on $(Q_{2,\beta}, Q_{3,\beta})$ \textup{(}$\beta < 1$, $\mathcal{M}^\beta(E) < \infty$\textup{)}, open affine segments in $\partial_{\mathrm{I}} S(E)$ with finite endpoint characteristics, and unconditionally on $(Q_1, Q_{4,\gamma_{\mathrm{A}}})$ whenever $d \ge 3$ or $d = 2$, $\gamma_{\mathrm{A}} < \frac{1}{2}$ \textup{(}plus $L^{d/(d-1),1} \to L^{q_0,1}$ on $(Q_{2,1}, Q_{3,1})$ in $d \ge 3$\textup{)}. When $d = 2$ and $\mathbf{t} \in C^\infty([1,2]; (0,\infty)^2)$, the equivalences also hold on $\partial_{\mathrm{II}} S(E)$ and strong type holds unconditionally on all of $(Q_1, Q_{4,\gamma_{\mathrm{A}}})$ for every $\gamma_{\mathrm{A}} \in [0,1]$, on $(Q_{2,1}, Q_{4,1})$ at $E = [1,2]$, and on open affine segments with finite endpoint characteristics in $\partial_{\mathrm{I}} S(E) \cup \partial_{\mathrm{II}} S(E)$.

\item \emph{Sharp phase transition and general curved exact-multiplicity refutation outside $\mathcal{K}_\Sigma$.}
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item At the parabolic boundary $\mathbf{t}(s) = (s,\dots,s,s^2)$ on $\Sigma = \Sph^{d-1}$, every nonempty $E \subset [1,2]$ and every $(u,v) \in \overline{\mathcal{T}_{E,\mathbf{t}}^{\Sph^{d-1}}} \cap H_+$ satisfy
\begin{equation}\label{eq:parabolic-nec}
\Psi_E^{\mathrm{par}}(u,v) := v\,\nu_E^\sharp\!\Big(\frac{\alpha(u,v)}{2}\Big) - \Big(\frac{d-1}{4} + \frac{3d+1}{4}v - \frac{d+3}{4}u\Big) \;\le\; 0,
\end{equation}
which cuts an open region out of $\Int(S(E))$ whenever $\gamma_{\mathrm{qA}}(E) > 0$, whereas $\Psi_E^{\mathrm{par}}(u,v)$ reduces to $u - dv$ on $\{u + v \le 1\}$ \textup{(}and satisfies $\Psi_E^{\mathrm{par}} \le 0$ throughout $S(E)$\textup{)} when $\gamma_{\mathrm{qA}}(E) = 0$.
\item For any admissible $\Sigma$ with $0 \in \Omega_\Sigma$ and $\mathbf{t} \in C^3([1,2]; (0,\infty)^d)$, suppose that at some $a_0 \in [1,2]$ we have $\partial_s h_+(a_0,\cdot) > 0$ on $\Sph^{d-1}$ while $\mathbf{r}(a_0) \notin \mathcal{K}_\Sigma$. By Part~\textup{(a)(ii)}, there exists $\nu_0 \in \Sph^{d-1}$ where $\nabla_\xi^2\partial_s h_+(a_0,\nu_0)|_{\nu_0^\perp}$ has positive nullity $k \in \{1,\dots,d-1\}$; when $\Sigma = \Sph^{d-1}$ with $r_1(a_0) = r_{\min}$ and $r_d(a_0) = r_{\max} \ge 2 r_{\min}$, this equals
\[
k = 1 + \#\Big\{j \notin \{1,d\} : r_j(a_0) = \frac{r_{\min}+r_{\max}}{3}\Big\}.
\]
Setting $e := \frac{3(d-1) - k}{8}$, every $\beta$-Ahlfors regular $E_\beta \subset [1,2]$ \textup{(}$\beta \in (0,1]$\textup{)} containing $a_0$ and every $(u,v) \in \overline{\mathcal{T}_{E_\beta,\mathbf{t}}^\Sigma}$ obey
\begin{equation}\label{eq:curved-deg-nec}
(1 + e)u - \Big(d - \frac{3}{4}\beta - e\Big)v \;\le\; e,
\end{equation}
violating $Q_{4,\beta} \in S(E_\beta)$ by exact excess $\frac{\beta k}{4(d^2 + 2\beta - 1)} > 0$.
\end{enumerate}

\item \emph{Global homogeneous nonisotropic dilation groups $\delta_s\Sigma$.} Let $\mathbf{a} \in (0,\infty)^d$ \textup{(}$Q = \sum_{i=1}^d a_i$\textup{)} and $\mathcal{E} \subset (0,\infty)$ be nonempty \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item \emph{Global diagonal $L^p$, planar Kakeya blowup, and Lorentz barrier.} Whenever $d \ge 3$ \textup{(}for every $\Sigma$ and $\mathbf{a}$\textup{)}, or $d = 2$ with $\beta < 1$ \textup{(}for every $\Sigma$ and $\mathbf{a}$\textup{)}, or $\Sigma = D_{\mathbf{A}}\Sph^1$ \textup{(}for every $\mathbf{a}$ and $\beta$\textup{)}, or $d = 2$ and $\beta = 1$ with $\mathbf{a} \in \mathcal{K}_\Sigma$, we have $\|\mathcal{M}_{\mathcal{E},\mathbf{a},0}^\Sigma\|_{L^p \to L^p} < \infty$ for all $p \in (1 + \frac{\beta}{d-1}, \infty]$.

Conversely, in $d = 2$ there exists an explicit admissible closed $C^\infty$ strictly convex curve $\Sigma_{\mathrm{par}} = \partial\Omega_{\Sigma_{\mathrm{par}}}$ enclosing the origin ($0 \in \Omega_{\Sigma_{\mathrm{par}}}$) for which $\mathcal{M}_{[1,2], (1,2), 0}^{\Sigma_{\mathrm{par}}}$ and $\mathcal{M}_{(0,\infty), (1,2), 0}^{\Sigma_{\mathrm{par}}}$ are unbounded on $L^p(\R^2)$ for every $p \in [1,\infty)$. Across all $d \ge 2$, admissible $\Sigma$ with $0 \in \Omega_\Sigma$, and $\mathbf{a} \in (0,\infty)^d$, if $\#\{k \in \Z : \mathcal{E}_{2^k} \ne \emptyset\} = \infty$, then $\mathcal{M}_{\mathcal{E},\mathbf{a}, Q(u_0-v_0)}^\Sigma : L^{p_0,r}(\R^d) \to L^{q_0,s}(\R^d)$ fails on $\{u_0 = d v_0\}$ whenever $r > q_0$ or $s < p_0$.
\item \emph{Global fractional and $R$-uniform characterization under $\mathbf{a} \in \mathcal{K}_\Sigma$.} If $\mathbf{a} \in \mathcal{K}_\Sigma$, then
\begin{equation}\label{eq:noniso-frac}
\begin{aligned}
\Int(S(\mathcal{E})) \cup [Q_1, Q_{2,\beta}) &\subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}} \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}} \\
&\subset \overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}}} = \overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}} = S(\mathcal{E}),
\end{aligned}
\end{equation}
and the single-scale endpoint bounds of Part~\textup{(b)} hold uniformly across $\mathcal{E}_R$.
\item \emph{Sharp curved converse outside $\mathcal{K}_\Sigma$.} If $\langle D_{\mathbf{a}}\omega, \nu_\Sigma(\omega)\rangle > 0$ on $\Sigma$ while $\mathbf{a} \notin \mathcal{K}_\Sigma$ \textup{(}with nullity $k \ge 1$ as in Part~\textup{(c)(ii)}\textup{)}, then every $(u,v) \in \overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}}$ satisfies~\eqref{eq:curved-deg-nec} at $\beta = \beta_{1/4}(\mathcal{E})$. Hence $\overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}}} \subset \overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}} \subsetneq S(\mathcal{E})$ whenever $\beta_{1/4}(\mathcal{E}) > (1 - \frac{k}{3(d-1)})\gamma_{\mathrm{qA}}(\mathcal{E})$ \textup{(}in particular whenever $\beta_{\mathcal{E}} > \frac{1}{4} + (\frac{3}{4} - \frac{k}{4(d-1)})\gamma_{\mathrm{qA}}(\mathcal{E})$, such as $\beta_{\mathcal{E}} = 1$, without any Ahlfors regularity hypothesis; and for $\Sigma = \Sph^{d-1}$, $\mathbf{a} = c(1,\dots,1,2)$ whenever $\gamma_{\mathrm{qA}}(\mathcal{E}) > 0$\textup{)}.
\end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Conceptual intuition and proof architecture}\label{subsec:roadmap}

For anisotropic dilations $D_{\mathbf{t}(s)}\Sigma$, the time derivative $\partial_s h_\pm(s,\xi)$ equals $G_\pm(\eta) = \langle \nabla h_\pm^\Sigma(\eta), R(s)\eta\rangle$ at $\eta = D_{\mathbf{t}(s)}\xi$. Differentiating twice in a tangential direction $w \perp \eta$ balances the curvature term $2\langle R w, \nabla^2 h_\pm^\Sigma(\eta) w\rangle$ against a third-derivative drift $D^3 h_\pm^\Sigma(\eta)[w,w,R\eta]$. At a coordinate pole $\eta = \pm e_a$ along a transverse axis $w = e_b$ ($b \ne a$), Euler homogeneity forces $D^3 h_+^\Sigma(\pm e_a)[e_b,e_b,\pm e_a] = -\partial_b^2 h_+^\Sigma(\pm e_a)$, yielding the universal coefficient $2 r_b - r_a$ in~\eqref{eq:cone-hessian} and forcing $\mathcal{K}_\Sigma \subseteq \{\max_a r_a < 2\min_b r_b\}$, while non-axis-aligned geometry (such as tilted ellipses) can shrink $\mathcal{K}_\Sigma$ strictly inside this factor-of-$2$ sector (Figure~\ref{fig:log-slope-cone}).

Inside $\mathcal{K}_\Sigma$, the four-way hypothesis split of Theorem~\ref{thm:anisotropic}\textup{(b)} arises solely at the critical planar endpoint $d = 2$, $\beta = 1$: the elementary $L^2$ bound $2^{-j(d-1)/2} N(E, 2^{-j})^{1/2} \sim 1$ loses all frequency decay there, forcing reliance on $L^p$ decay for some $p > 2$---supplied either by $L^5$ conic bilinear restriction (requiring $\mathbf{t} \in C^\infty$ for Jungjin Lee's smooth-phase theorem~\cite{LeeJ2011}) or by the $L^{12}$ bound of Lee, Lee, and Oh~\cite{LeeLeeOh2025} for merely Lipschitz dilations of axis-aligned ellipses. Conversely, whenever $\mathbf{r} \notin \mathcal{K}_\Sigma$ while shell nesting $\partial_s h_+ > 0$ still holds, the tangential Hessian of $\partial_s h_+$ develops a zero-eigenvalue subspace of dimension $k \ge 1$, creating a third-order parabolic tangency where caps of width $\delta^{1/4}$ along the $k$ degenerate directions and $\delta^{3/8}$ along the remaining $d - 1 - k$ nondegenerate directions stay aligned across time windows of length $\delta^{1/4}$. In the plane, matching a smooth convex curve to a parabola along a short arc turns $(s, s^2)$-dilations into a Besicovitch--Kakeya family that destroys every $L^p$ bound ($p < \infty$).

\begin{figure}[t!]
\centering
\begin{tikzpicture}[scale=1.02, every node/.style={font=\footnotesize}]
  % Nesting cone (1/4, 4) for Q = (5 4; 4 5)
  \fill[gray!12] (0,0) -- (3.6, 0.9) -- (3.6, 3.6) -- (0.9, 3.6) -- cycle;
  % Universal sphere cone K_{S^1} = (1/2, 2)
  \fill[blue!14] (0,0) -- (3.6, 1.8) -- (3.6, 3.6) -- (1.8, 3.6) -- cycle;
  % Tilted ellipse cone K_{Sigma_Q} = (2/3, 3/2)
  \fill[blue!35, opacity=0.72] (0,0) -- (3.6, 2.4) -- (3.6, 3.6) -- (2.4, 3.6) -- cycle;
  % Axes
  \draw[->, thin] (0,0) -- (4.05,0) node[right] {$r_1$};
  \draw[->, thin] (0,0) -- (0,4.05) node[left] {$r_2$};
  % Rays
  \draw[dashed, gray!65!black] (0,0) -- (3.6, 0.9);
  \draw[dashed, gray!65!black] (0,0) -- (0.9, 3.6);
  \draw[thick, red!65!black] (0,0) -- (3.6, 1.8);
  \draw[thick, red!65!black] (0,0) -- (1.8, 3.6);
  \draw[thick, blue!60!black] (0,0) -- (3.6, 2.4);
  \draw[thick, blue!60!black] (0,0) -- (2.4, 3.6);
  \draw[densely dotted, black!75] (0,0) -- (3.55, 3.55);
  % Labels
  \node[red!65!black, font=\scriptsize, anchor=south] at (1.80, 3.64) {$r_2 = 2 r_1$};
  \node[red!65!black, font=\scriptsize, anchor=west] at (3.64, 1.80) {$r_2 = \frac{1}{2} r_1$};
  \node[blue!60!black, font=\scriptsize, anchor=west] at (3.64, 2.42) {$\frac{2}{3} r_1$};
  \node[gray!60!black, font=\scriptsize, anchor=west] at (3.64, 0.90) {$\frac{1}{4} r_1$};
  \node[blue!55!black, font=\scriptsize\bfseries] at (3.08, 2.55) {$\mathcal{K}_{\Sigma_Q}$};
  \node[blue!50!black, font=\tiny, rotate=30] at (3.12, 1.82) {$\mathcal{K}_{\Sph^1}$};
  \node[gray!50!black, font=\scriptsize, rotate=70] at (0.90, 2.38) {nesting only};
\end{tikzpicture}
\caption{The open convex log-slope cone $\mathcal{K}_\Sigma$ in $d = 2$ (Theorem~\ref{thm:anisotropic}\textup{(a)(iii)}). It always lies inside the universal factor-of-$2$ cone $\mathcal{K}_{\Sph^1} = \{\frac{1}{2} r_1 < r_2 < 2 r_1\}$, and shrinks strictly to $(\frac{2}{3},\frac{3}{2})$ for the tilted ellipse $Q = (\begin{smallmatrix} 5 & 4 \\ 4 & 5 \end{smallmatrix})$ inside its wider shell-nesting sector $(\frac{1}{4},4)$.}
\label{fig:log-slope-cone}
\end{figure}

The proof combines four modular components. After establishing logarithmic-to-dyadic covering equivalence on $(0,\infty)$ alongside the local inputs imported from~\cite{Le2026LA} (Section~\ref{sec:prelim}), we build the variable-coefficient single-scale oscillatory engine inside $\mathcal{K}_\Sigma$, closing $d \ge 3$ and planar $u \ge \frac{1}{2}$ (Section~\ref{sec:osc}). In the plane for $u < \frac{1}{2}$, the anisotropic Wronskian adapts the non-inductive Zahl multiplicity closure (Section~\ref{sec:2d-hard}). Uniform-in-$\ell$ nonisotropic Marcinkiewicz projections then prove global diagonal $L^p$ boundedness and directly lift $R$-uniform bounds to $\Int(S(\mathcal{E}))$ for $u \le \frac{1}{2}$ (via $\ell^2 \hookrightarrow \ell^p \hookrightarrow \ell^q$), while Stein analytic interpolation along rays from $(1,0)$ closes $u > \frac{1}{2}$ against $L^2 \to L^{q_1}$ ($u + v < 1$) and the diagonal Calder\'on--Zygmund decay ($u + v \ge 1$) (Section~\ref{sec:noniso}). Finally, combining these positive engines with the cone-Hessian identity, exact-nullity third-order cap refutations, the planar Kakeya curve $\Sigma_{\mathrm{par}}$, and the quarter-scale converse completes Theorem~\ref{thm:anisotropic} (Section~\ref{sec:proofs}).

\section{Global Metric Equivalence and Core Inputs from \texorpdfstring{\cite{Le2026LA}}{[LA]}}\label{sec:prelim}

We import directly from our companion paper~\cite{Le2026LA} four unmodified local structural results: closure invariance on $[1,2]$ and the convexity and $1$-Lipschitz properties of $\nu_E^\sharp$ (\cite[Lemma~2.1]{Le2026LA}); the half-space description $E_1(u,v) = v - u$, $E_2(u,v) = u - dv$, $E_3(u,v) = du - (1-\beta)v - (d-1)$, and perspective convexity of $\Psi_E$ together with the convexity and interior description of $S(E)$ (\cite[Lemma~2.2]{Le2026LA}); curved spherical-cap quantitative necessity (\cite[Proposition~2.3 and Theorem~1.3(a)]{Le2026LA}); and the linearized Riesz--Thorin and unified Bourgain $J$-split lemmas (\cite[Lemma~3.3]{Le2026LA}), used alongside standard off-diagonal Marcinkiewicz interpolation~\cite[Theorem~1.4.19]{Grafakos2014}. For unbounded global dilation sets $\mathcal{E} \subset (0,\infty)$, the sole new preliminary is the equivalence between the logarithmic covering functional and the uniform dyadic Euclidean covering functionals.

\begin{lemma}[Global metric equivalence]\label{lem:metric-equiv}
Let $\mathcal{E} \subset (0,\infty)$ be nonempty, $\alpha \in \R$, and $\delta \in (0,1]$. Define
\begin{align*}
\Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha) &:= \sup_{\delta \le |J|_\times \le 1} |J|_\times^{-\alpha} N_\times(\mathcal{E} \cap J, \delta), \\
\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha) &:= \sup_{R > 0} \Lambda_\delta^{(\mathcal{E}_R)}(\alpha), \qquad
\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha) := \sup_{k \in \Z} \Lambda_\delta^{(\mathcal{E}_{2^k})}(\alpha).
\end{align*}
Then
\begin{equation}\label{eq:metric-equiv}
\begin{aligned}
2^{-|\alpha|-1}\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha)
&\le \Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha)
\le 2(\ln 2)^{-|\alpha|}\Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha), \\
\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha)
&\le \Lambda_{\delta,\mathrm{Euc}}^{(\mathcal{E})}(\alpha)
\le (2^{|\alpha|}+2)\Lambda_{\delta,\mathrm{dyad}}^{(\mathcal{E})}(\alpha).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
On $[1,2]$, the mean value theorem gives $\frac{t - s}{2\ln 2} \le \log_2(t/s) \le \frac{t - s}{\ln 2}$ for $1 \le s \le t \le 2$, whence $\frac{1}{2} N(A,\delta) \le N_\times(A,\delta) \le 2 N(A,\delta)$ for every $A \subset [1,2]$. Because $d_\times$ is multiplicatively invariant, rescaling any interval $J \subset (0,\infty)$ with $\delta \le |J|_\times \le 1$ by $R := \inf J$ maps $J$ into $[1,2]$ and yields the first chain in~\eqref{eq:metric-equiv}.

For any $R > 0$, choose $k \in \Z$ with $2^k \le R < 2^{k+1}$ and split $[R, 2R] = [R, 2^{k+1}] \cup [2^{k+1}, 2R]$. Each half rescales into $[1,2]$ under $2^{-k}$ or $2^{-(k+1)}$ with Euclidean lengths changing by at most a factor of $2$, giving the second chain in~\eqref{eq:metric-equiv}.
\end{proof}
\section{Variable-Coefficient Oscillatory Bounds}\label{sec:osc}

We assume $0 \in \Omega_\Sigma$ throughout this section (as in Theorem~\ref{thm:anisotropic}).

Adopt the Fourier transform $\widehat{f}(\xi) = \int_{\R^d} f(x) e^{-i\langle x,\xi\rangle}\,dx$. Fix a radial function $\chi \in C_c^\infty(\{\frac{1}{2} \le |\xi| \le 2\})$ with $0 \le \chi \le 1$ and $\sum_{j \in \Z} \chi(2^{-j}\xi) = 1$ ($\xi \ne 0$), set $\chi_0(\xi) := 1 - \sum_{j=1}^\infty \chi(2^{-j}\xi) \in C_c^\infty(\{|\xi| \le 2\})$, $\chi_j(\xi) := \chi(2^{-j}\xi)$ for $j \ge 1$, and $A_{\mathbf{t}}^{\Sigma,j} f := A_{\mathbf{t}}^\Sigma(\check{\chi}_j * f)$.

Consider any Lipschitz curve $\mathbf{t} : [1,2] \to [m_0, M_0]^d \subset (0,\infty)^d$ whose a.e.\ log-slope $\mathbf{r}(s) = (t_1'(s)/t_1(s), \dots, t_d'(s)/t_d(s))$ lies in a compact set $K \subset \mathcal{K}_\Sigma$. Recall that $\partial_s h_\pm(s,\xi) = G_\pm(D_{\mathbf{t}(s)}\xi)$, where $G_\pm(\zeta) := \langle \nabla h_\pm^\Sigma(\zeta), D_{\mathbf{r}}\zeta\rangle$ is $1$-homogeneous, linear in $\mathbf{r}$, and obeys $G_-(\zeta) = G_+(-\zeta)$ and $\nabla_\zeta^2 G_\pm(\zeta)\zeta = 0$. Consequently $\conv(K) \subset \mathcal{K}_\Sigma$, isotropic scaling $\mathbf{t}(s) = (s,\dots,s)$ has $\mathbf{r}(s) = s^{-1}(1,\dots,1) \in \mathcal{K}_\Sigma$ (since $G_\pm|_{\mathbf{r} = \mathbf{1}} = h_\pm^\Sigma$), and setting $\zeta := D_{\mathbf{t}(s)}\xi$, we have the uniform strict convexity on $\xi^\perp$:
\begin{equation}\label{eq:phase-convex}
\begin{aligned}
\langle \nabla_\xi^2(\partial_s h_\pm(s,\xi)) v, v\rangle
&= \langle \nabla_\zeta^2 G_\pm(\zeta) P_{\zeta^\perp} D_{\mathbf{t}(s)} v,\, P_{\zeta^\perp} D_{\mathbf{t}(s)} v\rangle \\
&\ge c_1(\Sigma, K, m_0, M_0)\, |\xi|^{-1} |v|^2.
\end{aligned}
\end{equation}
For $j \ge 0$, write $M_{E,\mathbf{t}}^{\Sigma,j} f(x) := \sup_{s \in E} |A_{\mathbf{t}(s)}^{\Sigma,j} f(x)|$. Thus $\sup_{s \in E} |A_{\mathbf{t}(s)}^\Sigma f(x)| \le \sum_{j=0}^\infty M_{E,\mathbf{t}}^{\Sigma,j} f(x)$ on $\mathcal{S}(\R^d)$.

\begin{lemma}[Unified variable-coefficient $q$-th power FTC transfer]\label{lem:q-ftc}
We retain from~\cite[Lemma~3.1]{Le2026LA} the polar-dual stationary-phase expansion of $\widehat{\sigma_\Sigma}(-\eta)$. Let $\mathbf{t} : [1,2] \to [m_0, M_0]^d$ be Lipschitz and let $E \subset [1,2]$ be nonempty. For $h \in (0,1]$, partition $[1,2]$ into $M_h := \lceil h^{-1}\rceil$ intervals $I_{k,h} = [a_k, a_k + \tilde{h}]$ of length $\tilde{h} := M_h^{-1} \in [\frac{1}{2}h, h]$, set $\mathcal{E}_{(h)} := \{a_k : I_{k,h} \cap E \ne \emptyset\}$ \textup{(}so $\#\mathcal{E}_{(h)} \le 3 N(E, h)$\textup{)}, and put $F_{(h)}^{(s)} := \mathcal{E}_{(h)} + s$ for $s \in [0,\tilde{h}]$. Writing $\tau$ for the discrete parameter variable on $F_{(h)}^{(s)}$ \textup{(}equipped with counting measure\textup{)}, for all $1 \le q < \infty$, $j \ge 0$, and $f \in \mathcal{S}(\R^d)$ we have
\begin{equation}\label{eq:q-ftc-unif}
\begin{aligned}
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^q(\R^d)}^q
&\le \|A_{\mathbf{t}(\tau)}^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(0)})}^q
+ q \Big(\int_0^{\tilde{h}} \|A_{\mathbf{t}(\tau)}^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(s)})}^q\,ds\Big)^{\frac{q-1}{q}} \\
&\quad \times \Big(\int_0^{\tilde{h}} \|\partial_\tau A_{\mathbf{t}(\tau)}^{\Sigma,j} f\|_{L^q(\R^d \times F_{(h)}^{(s)})}^q\,ds\Big)^{\frac{1}{q}}.
\end{aligned}
\end{equation}
Consequently, with $C = C(d,\Sigma,m_0,M_0,\|\mathbf{t}'\|_{L^\infty},\chi)$:
\begin{enumerate}
\item $\|M_{[1,2],\mathbf{t}}^{\Sigma,0} f\|_{L^q} \le C\|f\|_{L^p}$ for all $1 \le p \le q \le \infty$.
\item For all $j \ge 1$ and $1 \le p \le \infty$ \textup{(}$u = 1/p$\textup{)},
\begin{align*}
\|M_{[1,2],\mathbf{t}}^{\Sigma,j} f\|_{L^\infty} &\le C 2^{ju}\|f\|_{L^p}, \\
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^1} &\le CN(E, 2^{-j})\|f\|_{L^1}, \\
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^2} &\le C2^{-j\frac{d-1}{2}} N(E, 2^{-j})^{1/2}\|f\|_{L^2}.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
Applying the fundamental theorem of calculus to $t \mapsto |A_{\mathbf{t}(t)}^{\Sigma,j} f(x)|^q$ on each $I_{k,h}$, summing over $a_k \in \mathcal{E}_{(h)}$, integrating over $x \in \R^d$ by Tonelli's theorem, and invoking H\"older's inequality yield~\eqref{eq:q-ftc-unif}. On the Fourier side, taking a bump $\widetilde{\chi} \in C_c^\infty(\{\frac{1}{4} \le |\xi| \le 4\})$ equal to $1$ on $\supp\chi$ gives the derivative identity
\begin{equation}\label{eq:dt-identity}
\partial_s\big[\chi(2^{-j}\xi)\widehat{\sigma_\Sigma}(-D_{\mathbf{t}(s)}\xi)\big]
= 2^j \sum_{a=1}^d t_a'(s)\big[i(2^{-j}\xi_a)\widetilde{\chi}(2^{-j}\xi)\big]\big[\chi(2^{-j}\xi)\widehat{(\omega_a\sigma_\Sigma)}(-D_{\mathbf{t}(s)}\xi)\big],
\end{equation}
where each signed density decomposes into smooth positive measures via $\omega_a\sigma_\Sigma = (\omega_a + 2 M_\Sigma)\sigma_\Sigma - 2 M_\Sigma\sigma_\Sigma$.

For the kernel $K_{s,j}(z) := \int_\Sigma \check{\chi}_j(z + D_{\mathbf{t}(s)}\omega)\,d\sigma_\Sigma(\omega)$, Tonelli's theorem gives $\|K_{s,j}\|_{L^1} \le \|\check{\chi}_j\|_{L^1} \lesssim 1$, while covering $\Sigma$ by finitely many smooth graph patches gives $\|K_{s,j}\|_{L^\infty} \lesssim 2^{jd} \cdot 2^{-j(d-1)} = 2^j$ for $j \ge 1$ (and $\lesssim 1$ for $j = 0$).

H\"older's inequality therefore yields $\|M_{[1,2],\mathbf{t}}^{\Sigma,j} f\|_{L^\infty} \le (\sup_s \|K_{s,j}\|_{L^1}^{1-u}\|K_{s,j}\|_{L^\infty}^u)\|f\|_{L^p} \lesssim 2^{ju}\|f\|_{L^p}$. Applying~\eqref{eq:q-ftc-unif} with $(j,h) = (0,1)$ and with $(j,h) = (j, 2^{-j})$ for $q \in \{1,2\}$, using~\eqref{eq:dt-identity} and the stationary-phase decay $|\widehat{\sigma_\Sigma}(-D_{\mathbf{t}(s)}\xi)| \lesssim 2^{-j\frac{d-1}{2}}$ on $\supp\chi_j$, completes parts~\textup{(a)} and~\textup{(b)}.
\end{proof}

To prove single-scale $TT^*$ for a merely Lipschitz curve $\mathbf{t}$, we differentiate on a mesh of size $\delta = 2^{-j}$ \emph{before} expanding the stationary-phase amplitude $b_\pm^{\sigma'}(2^j D_{\mathbf{t}}\zeta)$ in a periodic Fourier series in $\mathbf{t}$. Differentiating before the Fourier expansion applies~\eqref{eq:dt-identity} to the exact oscillatory integral instead of differentiating Fourier modes along the merely Lipschitz curve $\mathbf{t}$.

\begin{proposition}[Unified variable-coefficient single-scale $TT^*$]\label{prop:ttstar}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible with $0 \in \Omega_\Sigma$, $\mathbf{t} : [1,2] \to [m_0, M_0]^d$ be Lipschitz with $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$ a.e.\ \textup{(}$K$ compact\textup{)}, $2 \le q_0 < \infty$, and $\alpha_0 := \frac{d-1}{2}(\frac{q_0}{2} - 1) \ge 0$. There exists $C = C(d,\Sigma,K,m_0,M_0,q_0) > 0$ \textup{(}independent of $j$ and $E$\textup{)} such that for every nonempty $E \subset [1,2]$, every $j \ge 1$, and every $f \in L^2(\R^d)$,
\begin{equation}\label{eq:ttstar-strong}
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^{q_0}(\R^d)}
\;\le\; Cj^{1/2}\, 2^{j\left(\frac{d+1}{2}\left(\frac{1}{2}-\frac{1}{q_0}\right)-\frac{d-1}{2}\right)} \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q_0} \|f\|_{L^2(\R^d)},
\end{equation}
and whenever $q_0 > 2$ \textup{(}equivalently $\alpha_0 > 0$\textup{)}, the $j^{1/2}$ loss drops completely in weak-$L^{q_0}$:
\begin{equation}\label{eq:ttstar-weak}
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^{q_0,\infty}(\R^d)}
\;\le\; C2^{j\left(\frac{d+1}{2}\left(\frac{1}{2}-\frac{1}{q_0}\right)-\frac{d-1}{2}\right)} \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q_0} \|f\|_{L^2(\R^d)}.
\end{equation}
\end{proposition}

\begin{proof}
By~\cite[Lemma~2.1]{Le2026LA} and density we may assume $E$ is compact, $f \in \mathcal{S}(\R^d)$, and $2^j \ge 2/m_0$ (small $j$ follow from Lemma~\ref{lem:q-ftc}\textup{(b)} and Bernstein's inequality).

We first perform the FTC-before-Fourier reduction on $2^{-j}$-grids. Set $h = \tilde{h} := 2^{-j}$ and $F_j^{(u)} := F_{(2^{-j})}^{(u)}$ for $u \in [0,\tilde{h}]$. Applying the fundamental theorem of calculus on each interval $I_{k,2^{-j}}$ to $s \mapsto A_{\mathbf{t}(s)}^{\Sigma,j} f(x)$ and invoking~\eqref{eq:dt-identity} express the supremum over $s \in E$ in terms of the discrete grid values on $F_j^{(0)}$ and an integral over $u \in [0,\tilde{h}]$ of operators with positive surface measures $\sigma' \in \{\sigma_\Sigma,\, (\omega_a + 2 M_\Sigma)\sigma_\Sigma\}$ acting on $f$ and on $R_{j,a} f$, where $\widehat{R_{j,a} g}(\xi) := i(2^{-j}\xi_a)\widetilde{\chi}(2^{-j}\xi)\widehat{g}(\xi)$ obeys $\|R_{j,a}\|_{L^2 \to L^2} \lesssim 1$.

To decouple the $\mathbf{t}$-dependence of the stationary-phase amplitude $b_\pm^{\sigma'}(2^j D_{\mathbf{t}}\zeta)$ from~\cite[Lemma~3.1]{Le2026LA}, fix $\psi_0 \in C_c^\infty((\frac{1}{2}m_0, 2M_0)^d)$ equal to $1$ on $[m_0, M_0]^d$ (so $|2^j D_{\mathbf{t}}\zeta| \ge \frac{1}{2}$ on $\supp\psi_0 \times \supp\chi$) and expand $\mathbf{t} \mapsto \psi_0(\mathbf{t})\chi(\zeta) 2^{j\frac{d-1}{2}} b_\pm^{\sigma'}(2^j D_{\mathbf{t}}\zeta)$ in a $2(M_0+1)$-periodic Fourier series on $(0, 2(M_0+1))^d$.

Repeated integration by parts in $\mathbf{t}$ yields Fourier coefficients $a_{j,\pm,n}^{\sigma'}(\zeta)$ ($n \in \Z^d$) satisfying $|\partial_\zeta^\mu a_{j,\pm,n}^{\sigma'}(\zeta)| \lesssim_{\Sigma,m_0,M_0,\mu} (1+|n|)^{-(d+2)}$, so the associated multipliers $A_{j,\pm,n}^{\sigma'}$ satisfy $\|A_{j,\pm,n}^{\sigma'}\|_{L^p \to L^p} \lesssim (1+|n|)^{-(d+2)}$ for all $1 \le p \le \infty$.

Pick $\varphi_1 \in C_c^\infty(\{\frac{1}{4} \le |\xi| \le 4\})$ equal to $1$ on $\supp\chi$, and set $g_{n,\sigma'} := A_{j,\pm,n}^{\sigma'} f$ and $U_\pm^{\mathbf{t},j} g(x,s) := (e^{\pm i h_\pm(s,D)}\varphi_1(2^{-j}D) g)(x)$. By~\eqref{eq:dt-identity}, the $s$-derivative produces the multipliers $R_{j,a}$ ($1 \le a \le d$), giving
\begin{equation}\label{eq:ftc-fourier}
\begin{aligned}
M_{E,\mathbf{t}}^{\Sigma,j} f(x)
&\lesssim 2^{-j\frac{d-1}{2}} \sum_{\pm,n,\sigma'} \bigg(\sup_{s' \in F_j^{(0)}} |U_\pm^{\mathbf{t},j} g_{n,\sigma'}(x,s')| \\
&\qquad + 2^j \|\mathbf{t}'\|_{L^\infty} \int_0^{\tilde{h}} \sum_{a=1}^d \sup_{s' \in F_j^{(u)}} |U_\pm^{\mathbf{t},j} R_{j,a} g_{n,\sigma'}(x,s')|\,du\bigg).
\end{aligned}
\end{equation}
Because $2^j \tilde{h} d\|\mathbf{t}'\|_{L^\infty} \lesssim_{d,K,M_0} 1$, applying Minkowski's inequality to~\eqref{eq:ftc-fourier} in $L^{q_0}(\R^d)$ and in $\|\cdot\|_{L^{q_0,\infty}}^*$ ($q_0 > 1$), together with
\[
\Big\|\sup_{s' \in F_j^{(u)}} |H(\cdot,s')|\Big\|_{L^{q_0,\infty}(\R^d)} \le \|H\|_{L^{q_0,\infty}(X_u)} \qquad \big(X_u := (\R^d \times F_j^{(u)}, dx \times \#)\big),
\]
reduces~\eqref{eq:ttstar-strong}--\eqref{eq:ttstar-weak} to $U_\pm^{\mathbf{t},j}$ on $X_u$ with constants independent of $j$ and $E$.

We now prove the scalar-$L^p(X_u)$ $TT^*$ estimate for $U_\pm^{\mathbf{t},j}$ on $X = X_u$ ($F := F_j^{(u)}$). Partition $F \times F$ into $\mathcal{Z}_{0,j}(s) := \{s' \in F : |s - s'| < 2^{-j}\}$ and $\mathcal{Z}_{n,j}(s) := \{s' \in F : 2^{n-j-1} \le |s - s'| < 2^{n-j}\}$ for $1 \le n \le j + 1$, and let $S_{n,j}$ be the corresponding summand of $U_\pm^{\mathbf{t},j}(U_\pm^{\mathbf{t},j})^*$. Its kernel has the form
\[
K_{n,j}(x,s; x',s') = 2^{jd} \int_{\R^d} e^{i\langle 2^j(x - x'),\, \xi\rangle \pm i 2^j(s - s')\widetilde{h}_{s,s'}(\xi)} |\varphi_1(\xi)|^2\,d\xi,
\]
with mean-value phase $\widetilde{h}_{s,s'}(\xi) := \int_0^1 \partial_\tau h_\pm((1-\tau)s' + \tau s, \xi)\,d\tau$. Because $\mathbf{r}(\tau) \in K \subset \mathcal{K}_\Sigma$ a.e.\ and $\conv(K) \subset \mathcal{K}_\Sigma$, inequality~\eqref{eq:phase-convex} guarantees that $\widetilde{h}_{s,s'}$ is smooth, $1$-homogeneous, and uniformly strictly convex on $\xi^\perp$ with $\widetilde{h}_{s,s'}(\xi) \ge c_0|\xi|$ and $\nabla_\xi^2\widetilde{h}_{s,s'}(\xi)|_{\xi^\perp} \ge c_1|\xi|^{-1} I_{d-1}$. Hence the stationary-phase estimate of~\cite[Proposition~3.2]{Le2026LA} gives
\[
\|S_{n,j}\|_{L^1(X) \to L^\infty(X)} \;\lesssim_{\Sigma,K,m_0,M_0}\; 2^{jd}\, 2^{-n\frac{d-1}{2}},
\]
completely uniformly in $j$ and $E$.

On $L^2(X)$, covering $[s - 2^{n-j} - \tilde{h}, s + 2^{n-j} + \tilde{h}] \cap [1,2]$ by at most $4$ subintervals of length $\min(1, 2^{n-j})$ shows that each slice contains at most $C2^{(n-j)\alpha_0}\Lambda_{2^{-j}}^{(E)}(\alpha_0)$ points of $F$. By $L^2$-unitarity of $e^{\pm i h_\pm(s,D)}$ and Schur's test,
\[
\|S_{n,j}\|_{L^2(X) \to L^2(X)} \;\lesssim\; 2^{(n-j)\alpha_0} \Lambda_{2^{-j}}^{(E)}(\alpha_0).
\]
Riesz--Thorin interpolation between $L^1(X) \to L^\infty(X)$ and $L^2(X) \to L^2(X)$ produces $\|S_{n,j}\|_{L^{q_0'}(X) \to L^{q_0}(X)}$ with exact $n$-exponent zero, yielding~\eqref{eq:ttstar-strong} upon summing $0 \le n \le j + 1$. When $q_0 > 2$, splitting $n \le n_*$ ($L^2$) against $n > n_*$ ($L^1 \to L^\infty$) verbatim as in~\cite[Proposition~3.2]{Le2026LA} removes the $j^{1/2}$ factor and proves~\eqref{eq:ttstar-weak}.
\end{proof}

Next we extend the curved planar conic bilinear restriction engine~\cite[Proposition~3.4]{Le2026LA} to smooth variable-coefficient dilations $\mathbf{t} \in C^\infty([1,2]; (0,\infty)^2)$ inside $\mathcal{K}_\Sigma$. The key step is reducing the variable-coefficient cone phase to the sharp $r = q_\circ/2 \in (\frac{5}{3}, 2)$ bilinear oscillatory integral theorem of Jungjin Lee~\cite{LeeJ2011} (which eliminates the $\tilde{\lambda}^\varepsilon$ loss of Sanghyuk Lee~\cite{LeeS2006} and reduces in the isotropic case to Candy~\cite{Candy2019}).

\begin{proposition}[Unified planar variable-coefficient conic bilinear restriction]\label{prop:bilinear-2d}
Let $d = 2$, $\Sigma \subset \R^2$ be admissible with $0 \in \Omega_\Sigma$, $\mathbf{t} \in C^\infty([1,2]; (0,\infty)^2)$ satisfy $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$ \textup{(}$K$ compact\textup{)}, and $E \subset [1,2]$ be nonempty.
\begin{enumerate}
\item For every $\alpha_0 \in (\frac{1}{3}, 1]$, every $q \in (\frac{8}{3} + 2\alpha_0, \infty)$ with $\frac{1}{p} = 1 - \frac{1 + 2\alpha_0}{q}$, and every $j \ge 1$,
\begin{equation}\label{eq:2d-bilinear}
\|M_{E,\mathbf{t}}^{\Sigma,j} f\|_{L^q(\R^2)}
\;\lesssim_{\Sigma,K,\mathbf{t},\alpha_0,q}\; \big(\Lambda_{2^{-j}}^{(E)}(\alpha_0)\big)^{1/q}\, 2^{j\left(1 - \frac{3 + 3\alpha_0}{q}\right)} \|f\|_{L^p(\R^2)}.
\end{equation}
\item For every $(u_0,v_0) \in \partial_{\mathrm{II}} S(E)$ \textup{(}with $\alpha_0 = \alpha(u_0,v_0)$ and $\nu_0 = \nu_E^\sharp(\alpha_0) = \nu_{\mathrm{crit}}(u_0,v_0)$\textup{)},
\[
\Big\|\sup_{s \in E} |A_{\mathbf{t}(s)}^\Sigma f(\cdot)|\Big\|_{L^{p_0,1}(\R^2) \to L^{q_0,\infty}(\R^2)}
\;\lesssim_{\Sigma,K,\mathbf{t},u_0,v_0}\; \mathcal{L}_E(\alpha_0,\nu_0)^{v_0}.
\]
\item For every $j \ge 1$,
\begin{equation}\label{eq:2d-L5}
\begin{aligned}
\|A_{\mathbf{t}(s)}^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])}
+ 2^{-j}\|\partial_s A_{\mathbf{t}(s)}^{\Sigma,j} f\|_{L^5(\R^2 \times [1,2])}
&\;\lesssim_{\Sigma,K,\mathbf{t}}\; 2^{-\frac{1}{4} j} \|f\|_{L^5(\R^2)}, \\
\|M_{[1,2],\mathbf{t}}^{\Sigma,j} f\|_{L^5(\R^2)}
&\;\lesssim_{\Sigma,K,\mathbf{t}}\; 2^{-\frac{1}{20} j} \|f\|_{L^5(\R^2)}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Write $N := 2^j$; we may assume $N \ge \max(16, 2/m_0)$, as smaller $N$ are handled by Lemma~\ref{lem:q-ftc}. Set $q_\circ := \frac{1}{2}(\frac{10}{3} + \min(4, 2 + 4\alpha_0, 2q - 2 - 4\alpha_0)) \in (\frac{10}{3}, 4)$; placing $q_\circ$ strictly between Jungjin Lee's sharp bilinear threshold $\frac{10}{3}$ (so $r = q_\circ/2 > \frac{5}{3}$) and $\min(4, 2 + 4\alpha_0, 2q - 2 - 4\alpha_0)$ keeps the intermediate interpolation exponents $q_* = \frac{1}{2}(q_\circ + 2 + 4\alpha_0) \in (q_\circ, q)$ and $p_* = \frac{2q_*}{q_\circ} \in (2, q_*)$ of~\cite[Proposition~3.4]{Le2026LA} strictly inside their valid range.

We first establish the variable-coefficient bilinear conic restriction bound at scale $(N,\theta)$ for $U_m f_m(x,s) := (e^{\pm i h_\pm(s,D)} f_m)(x)$ (the minus branch reduces to $e^{+i h_+}$ via conjugation and $(x,\xi) \mapsto (-x,-\xi)$). We claim that there exists $c_0 = c_0(\Sigma,K,\mathbf{t}) \in (0, \frac{1}{400}]$ such that for all $q_\circ \in (\frac{10}{3}, 4)$, $\theta \in [N^{-1/2}, c_0]$, arcs $\Theta_1, \Theta_2 \subset \Sph^1$ of length at most $2\theta$ with $\dist(\Theta_1,\Theta_2) \in [\frac{1}{2}\theta, 12\theta]$ (or $\le 12\theta$ if $\theta \le 2 N^{-1/2}$), and $\supp\widehat{f_m} \subset \{\frac{1}{4}N \le |\xi| \le 4N,\, \xi/|\xi| \in \Theta_m\}$,
\begin{equation}\label{eq:bilinear-scale}
\begin{aligned}
\|(U_1 f_1)(U_2 f_2)\|_{L^{q_\circ/2}(\R^2 \times [1,2])} &\lesssim_{\Sigma,K,\mathbf{t},q_\circ} N^{2 - \frac{6}{q_\circ}} \theta^{1 - \frac{6}{q_\circ}} \|f_1\|_{L^2}\|f_2\|_{L^2}, \\
\|(U_1 f_1)(U_2 f_2)\|_{L^\infty(\R^2 \times [1,2])} &\lesssim_{\Sigma,K,\mathbf{t}} N\theta^2 \|f_1\|_{L^\infty}\|f_2\|_{L^\infty}.
\end{aligned}
\end{equation}
The $(\infty,\infty)$ bound follows from covering $\Theta_m$ by $O(\theta N^{1/2})$ caps of width $N^{-1/2}$ and integrating by parts three times in rotated parabolic coordinates, while Plancherel and Cauchy--Schwarz settle $\theta \le 2 N^{-1/2}$.

For $2 N^{-1/2} < \theta \le c_0$, set $r := q_\circ/2 \in (\frac{5}{3}, 2)$ and $\tilde{\lambda} := N\theta^2 \ge 4$. Subdividing $\Theta_m$ into $\frac{1}{20}\theta$-subarcs and rotating the center $\omega_0$ of the first subarc to $e_1$ via $R_{\omega_0} \in SO(2)$, set $\tilde{x} := R_{\omega_0}^T x$, $F_{\omega_0}(s,u) := h_+(s, R_{\omega_0}(1,u))$, and $c(s) := \partial_u^2 F_{\omega_0}(s,0)$. Since $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$, inequality~\eqref{eq:phase-convex} gives $c'(s) = \langle \nabla_\xi^2(\partial_s h_+(s,\omega_0))\omega_0^\perp, \omega_0^\perp\rangle \ge c_{\min}(\Sigma,K,m_0,M_0) > 0$, so $\tau := \frac{1}{2} c(s)$ is a smooth diffeomorphism of $[1,2]$ onto $[\tau_{\min}, \tau_{\max}]$.

Perform the parabolic rescaling $\xi = N R_{\omega_0}(\eta_1, \theta\eta_2)$ together with
\[
(\tilde{y}_1, \tilde{y}_2, \tau) := \Big(\theta^{-2}(\tilde{x}_1 + F_{\omega_0}(s,0)) - 100\tau,\; \theta^{-1}(\tilde{x}_2 + \partial_u F_{\omega_0}(s,0)),\; \frac{1}{2} c(s)\Big),
\]
for which $dx\,ds \sim \theta^3 d\tilde{y}\,d\tau$ and $\|g_m\|_{L^2(d\eta)} \sim N^{-1}\theta^{-1/2}\|f_m\|_{L^2}$. This converts $U_m f_m(x,s) = N^2\theta\,(\mathcal{W}_m^{\tilde{\lambda}} g_m)(\tilde{y},\tau)$ into a bilinear oscillatory integral with $1$-homogeneous cone phase
\[
\widetilde{\Psi}_\theta(\tilde{y},\tau;\eta) = \langle \tilde{y}, \eta\rangle + \tau\Big(100\eta_1 + \frac{\eta_2^2}{\eta_1}\Big) + \theta\eta_1\widetilde{R}_\theta\Big(\tau, \frac{\eta_2}{\eta_1}\Big).
\]
Setting $q_\theta := \partial_\tau\widetilde{\Psi}_\theta$ and $s_m := \eta_2^{(m)}/\eta_1^{(m)}$, direct differentiation verifies $\operatorname{rank}\partial_{\tilde{y}\eta}^2\widetilde{\Psi}_\theta = 2$, positive curvature $\partial_{\eta_2}^2 q_\theta = \frac{2}{\eta_1} + O(\theta) \ge \frac{1}{4}$, and uniform transversality
\[
\Big|\Big\langle \frac{\eta^{(m)}}{|\eta^{(m)}|},\, \nabla_\eta q_\theta(\tau,\eta^{(2)}) - \nabla_\eta q_\theta(\tau,\eta^{(1)})\Big\rangle\Big|
= \frac{(s_2 - s_1)^2}{\sqrt{1 + s_m^2}} + O(\theta) \ge c_1 > 0.
\]

Partitioning $[\tau_{\min},\tau_{\max}]$ into $O_{\Sigma,\mathbf{t},\epsilon_0}(1)$ intervals of length at most $\epsilon_0$ and tiling $\R^2_{\tilde{y}} = \bigsqcup_{k \in \Z^2} \epsilon_0(k + [0,1)^2)$ via the rescaled Fourier inverse $\tilde{f}_m(\tilde{w}) = (\frac{\tilde{\lambda}}{2\pi})^2 \int e^{i\tilde{\lambda}\langle \tilde{w},\eta\rangle} g_m(\eta)\,d\eta$ with ten-fold $\eta$-integration by parts outside $\{|\tilde{w} - \epsilon_0 k| \le 4 C_2\}$, we apply Jungjin Lee~\cite[Theorem~1.1]{LeeJ2011} together with $\ell^1 \hookrightarrow \ell^r$ to establish~\eqref{eq:bilinear-scale}.

Parts~\textup{(a)} and~\textup{(b)} follow by inserting~\eqref{eq:bilinear-scale} into~\cite[Proposition~3.4]{Le2026LA}. Under the $L^{q/2}_x$-isometric shift $\tilde{x} \mapsto \tilde{x} - (F_{\omega_0}(s,0), \partial_u F_{\omega_0}(s,0))$, the residual phase obeys $\partial_s\widetilde{\phi} = O(N\theta^2)$ uniformly in $\tilde{x}$, preserving the discrete-$E_j$ Sobolev step on $|s - s'| \le \min(\frac{1}{4}, N^{-1}\theta^{-2})$. Interpolating~\eqref{eq:bilinear-scale}, summing the Whitney decomposition, and combining~\eqref{eq:ftc-fourier} with~\eqref{eq:q-ftc-unif} at $h = N^{-1}$ prove~\eqref{eq:2d-bilinear}.

Applying the Bourgain $J$-split~\cite[Lemma~3.3(b)]{Le2026LA} between Lemma~\ref{lem:q-ftc}\textup{(b)} at $(1,0)$ and~\eqref{eq:2d-bilinear} yields part~\textup{(b)}. Finally, interpolating at $q_\circ = \frac{7}{2}$ with unit-square tiling (as in~\cite[Proposition~3.4]{Le2026LA}) yields the first bound in~\eqref{eq:2d-L5}, and applying~\eqref{eq:q-ftc-unif} at $q = 5$, $h = 1$, $E = [1,2]$ gives the second.
\end{proof}

\begin{proposition}[$R$-uniform sufficiency for $d \ge 3$ and $d = 2$, $u \ge \frac{1}{2}$]\label{prop:single-scale}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible with $0 \in \Omega_\Sigma$, $E \subset [1,2]$ be nonempty \textup{(}$\beta = \beta_E$\textup{)}, and $\mathbf{t} : [1,2] \to [m_0, M_0]^d$ be Lipschitz with $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$ a.e.\ \textup{(}assuming $\mathbf{t} \in C^\infty$ in $d = 2$ for $\beta = 1$ at $[Q_1, Q_{2,1})$ and $(\frac{1}{2},\frac{1}{2})$, $\partial_{\mathrm{II}} S(E)$, $(Q_1, Q_{4,\gamma_{\mathrm{A}}})$ with $\gamma_{\mathrm{A}} \ge \frac{1}{2}$, and $(Q_{2,1}, Q_{4,1})$\textup{)}. Then $S(E) \cap \{u \ge \frac{1}{2}\} \subset \overline{\mathcal{T}_{E,\mathbf{t}}^\Sigma}$ and $[Q_1, Q_{2,\beta}) \subset \mathcal{T}_{E,\mathbf{t}}^\Sigma$ in every $d \ge 2$, $S(E) \subset \overline{\mathcal{T}_{E,\mathbf{t}}^\Sigma}$ when $d \ge 3$, and all local endpoint assertions of Theorem~\ref{thm:anisotropic}\textup{(b)} hold.
\end{proposition}

\begin{proof}
Replacing~\cite[Lemma~3.1, Proposition~3.2, and Proposition~3.4]{Le2026LA} by Lemma~\ref{lem:q-ftc}, Proposition~\ref{prop:ttstar}, and Proposition~\ref{prop:bilinear-2d} inside the Bourgain $J$-split and off-diagonal Marcinkiewicz proof of~\cite[Proposition~3.5]{Le2026LA} carries through verbatim at every step.

On $\partial_{\mathrm{I}} S(E)$, setting $\tau = 2(1 - u_0)$ and $q_1 = \frac{2(1 - u_0)}{v_0} \ge 2$ (so $\frac{\tau}{q_1} = v_0$) and applying the $J$-split between $(1,0)$ and~\eqref{eq:ttstar-weak} yields norm $\lesssim \mathcal{L}_E(\alpha_0,\nu_0)^{v_0}$, while $\partial_{\mathrm{II}} S(E)$ is Proposition~\ref{prop:bilinear-2d}\textup{(b)}.

On $[Q_{2,\beta}, Q_{3,\beta}]$ ($\beta < d - 1$, valid for every Lipschitz $\mathbf{t} : [1,2] \to [m_0,M_0]^d$ since it uses only Lemma~\ref{lem:q-ftc}), the $J$-split between $(1,0)$, $(1,1)$, and $(\frac{1}{2},\frac{1}{2})$ yields norm $\lesssim \mathcal{M}^\beta(E)^{v_0}$, upgraded by off-diagonal Marcinkiewicz to strong type on $(Q_{2,\beta}, Q_{3,\beta})$ when $\beta < 1$ and by Lorentz splitting to $L^{d/(d-1),1} \to L^{q_0,1}$ with norm $\lesssim 1$ on $(Q_{2,1}, Q_{3,1})$ in $d \ge 3$.

In $d = 2$ at $\beta = 1$ ($\mathbf{t} \in C^\infty$), interpolating $\|M_{[1,2],\mathbf{t}}^{\Sigma,j}\|_{L^2 \to L^2} \lesssim 1$ with~\eqref{eq:2d-L5} and $(0,0)$ closes $[Q_1, Q_{2,1})$ and $(\frac{1}{2},\frac{1}{2})$, while interpolating $P = (\frac{1}{2},\frac{1}{2})$ with~\eqref{eq:2d-bilinear} at $A_{\mathrm{L}} = (\frac{23}{59}, \frac{12}{59})$ and $B_{\mathrm{L}} = (\frac{1}{2}, \frac{1}{6})$ yields strong type with norm $\lesssim 1$ on $(Q_{2,1}, Q_{4,1})$.

Finally, for $d \ge 3$, $u(Q_{4,1}) > \frac{1}{2}$ places $\{\frac{1}{2}\} \times [\frac{1}{2d}, \frac{1}{2}] \subset S(E)$, so radial interpolation from $(0,0)$ closes all of $S(E)$.
\end{proof}
\section{Non-Inductive Two-Dimensional Extension for \texorpdfstring{$u < 1/2$}{u < 1/2}}\label{sec:2d-hard}

In dimension $d = 2$, we retain from~\cite[\S4]{Le2026LA} the parameters $(u_0, v_0, q_1, v_1)$ associated with $\alpha_0 \in (0,1]$ and $\nu_0 \in [\alpha_0, 1]$ ($\alpha_0 + \nu_0 > 1$):
\begin{equation}\label{eq:2d-params}
v_0 := \frac{1}{3 + 3\alpha_0 - \nu_0}, \quad
u_0 := \frac{2 + \alpha_0 - \nu_0}{3 + 3\alpha_0 - \nu_0} < \frac{1}{2}, \quad
q_1 := 2(3 - 2\nu_0) \in [2,4), \quad
v_1 := \frac{1}{q_1},
\end{equation}
together with Zahl's localized $C^2$ $r$-ball multiplicity bound~\cite[Proposition~4.3]{Le2026LA} (derived from~\cite[Proposition~4.4]{Zahl2026}). Only the cinematic Wronskian check changes for a curved anisotropic dilation $\mathbf{t} : [1,2] \to [m_0, M_0]^2$ with $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$ a.e.

\begin{proposition}[Anisotropic 2D $u < \frac{1}{2}$ closure]\label{prop:2d-extension}
Let $d = 2$, $\Sigma \subset \R^2$ be admissible with $0 \in \Omega_\Sigma$, and $\mathbf{t} : [1,2] \to [m_0, M_0]^2$ be Lipschitz with $\mathbf{r}(s) \in K \subset \mathcal{K}_\Sigma$ a.e.\ \textup{(}$K$ compact\textup{)}. Assume~\eqref{eq:2d-params}, and define the $\delta$-tubular maximal operator
\[
M_{E,\mathbf{t}}^{\Sigma,(\delta)} f(x) := \sup_{s \in E} \frac{1}{\delta} \int_{(x + D_{\mathbf{t}(s)}\Sigma)^\delta} |f(y)|\,dy.
\]
For every $\varepsilon > 0$ there exist $\eta_\varepsilon = \eta_\varepsilon(\Sigma,\varepsilon) > 0$ and $C_\varepsilon = C(\alpha_0,\nu_0,\varepsilon,\Sigma,K,m_0,M_0) < \infty$ such that for every $\delta \in (0,\frac{1}{2}]$, every $A_0 \ge 1$, every nonempty $E \subset [1,2]$ obeying $\Lambda_{2^{-k}}^{(E)}(\alpha_0) \le A_0\, 2^{k(\nu_0 + \eta_\varepsilon)}$ for all $k \ge 0$, every finite-measure $F \subset \R^2$, and every $\lambda > 0$,
\begin{equation}\label{eq:2d-tubular-ext}
\lambda \cdot \big|\{x \in \R^2 : M_{E,\mathbf{t}}^{\Sigma,(\delta)}\one_F(x) > \lambda\}\big|^{v_0}
\;\le\; C_\varepsilon\, A_0^{v_0}\, \delta^{-\varepsilon}\, |F|^{u_0}.
\end{equation}
\end{proposition}

\begin{proof}
We verify the two modifications to~\cite[Lemma~4.2 and Theorem~4.1]{Le2026LA}. First, applying the nonnegative compact-Fourier majorant $K_\delta(w) = (2\delta)^{-2}\check{\Phi}_0(w/(2\delta))$ of~\cite[Lemma~4.2]{Le2026LA} reduces $M_{E \cap I_r, \mathbf{t}}^{\Sigma,(\delta)} f$ to $\sum_{2^k < 2\delta^{-1}} M_{E \cap I_r, \mathbf{t}}^{\Sigma,k}(|f| * K_\delta)$. Replacing~\cite[Lemma~3.1 and Proposition~3.2]{Le2026LA} by Lemma~\ref{lem:q-ftc} and Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-strong} yields the local-$r$ estimate
\begin{equation}\label{eq:local-r-ext}
\big\|M_{E \cap I_r,\mathbf{t}}^{\Sigma,(\delta)} f\big\|_{L^{q_1}(B_r)}
\;\le\; C_{\mathrm{A}}(\alpha_0,\nu_0,\eta',\Sigma,K,m_0,M_0)\, A_0^{v_1}\, \delta^{-\eta'}\, r^{(\alpha_0+\nu_0-1)v_1}\, \|f\|_{L^2(\R^2)}
\end{equation}
for all $r \in (0, 4]$.

Second, we verify the cinematic curve-family hypotheses of~\cite[Proposition~4.3]{Le2026LA}. When two parameters coincide ($s = \tilde{s}$), the corresponding upper graphs differ purely by spatial translation, where uniform separation holds immediately. Because $\mathbf{t}$ is merely Lipschitz and naive linear interpolation between $\mathbf{t}(\tilde{s})$ and $\mathbf{t}(s)$ can exit $\mathcal{K}_\Sigma$, for $s \ne \tilde{s}$ we set $\bar{\mathbf{r}} := \frac{\log\mathbf{t}(s) - \log\mathbf{t}(\tilde{s})}{s - \tilde{s}} \in \conv(K) \subset \mathcal{K}_\Sigma$ and connect $\mathbf{t}(\tilde{s})$ to $\mathbf{t}(s)$ via the log-linear path
\[
\tilde{\mathbf{t}}(\tau) := \exp\big(\log\mathbf{t}(\tilde{s}) + (\tau - \tilde{s})\bar{\mathbf{r}}\big)
\]
for $\tau$ between $\tilde{s}$ and $s$, whose $\tau$-log-slope is identically $\bar{\mathbf{r}} \in \conv(K) \subset \mathcal{K}_\Sigma$.

Set $\tilde{h}(\tau,\xi) := h_+^\Sigma(D_{\tilde{\mathbf{t}}(\tau)}\xi)$, $\eta(\varphi) := (\cos\varphi, \sin\varphi)$, $w(\varphi) := (-\sin\varphi, \cos\varphi)$, and
\[
\mathcal{R}(\tau,\varphi) := D_\xi^2 \tilde{h}(\tau,\eta(\varphi))[w(\varphi), w(\varphi)] > 0.
\]
The upper graph $y_2 = f(y_1; \tau)$ of $x + D_{\tilde{\mathbf{t}}(\tau)}\Sigma$, parameterized by outward normal angle $\varphi \in (0,\pi)$, satisfies $f' = -\cot\varphi$, $f'' = -(\sin^3\varphi\,\mathcal{R}(\tau,\varphi))^{-1}$, and $\partial_\varphi x_1 = \sin\varphi\,\mathcal{R}(\tau,\varphi)$ at fixed $y_1$. A direct Jacobian calculation together with~\eqref{eq:phase-convex} along $\tilde{\mathbf{t}}(\tau)$ (giving $\partial_\tau \mathcal{R}(\tau,\varphi) \ge c_1(\Sigma,K,m_0,M_0) > 0$) therefore yields the upper-graph Wronskian lower bound
\[
\det\frac{\partial(f,f',f'')}{\partial(x_2,x_1,\tau)}
= \frac{\partial_\tau \mathcal{R}(\tau,\varphi)}{\sin^6\varphi\, \mathcal{R}(\tau,\varphi)^3}
\;\ge\; c_{\min}(\Sigma,K,m_0,M_0) \;>\; 0,
\]
guaranteeing uniform cinematic separation $\inf \sum_{i=0}^2 |f^{(i)} - g^{(i)}| \ge c\|f - g\|_{C^2}$. Pairing~\eqref{eq:local-r-ext} with~\cite[Proposition~4.3]{Le2026LA} via the exact $r$-cancellation weight $\phi = \frac{2(\alpha_0+\nu_0-1)}{2\alpha_0+1}$ of~\cite[Theorem~4.1]{Le2026LA} proves~\eqref{eq:2d-tubular-ext}.
\end{proof}

Proposition~\ref{prop:2d-extension} supplies the $d = 2$, $u < \frac{1}{2}$ sufficiency region used to assemble Theorem~\ref{thm:anisotropic}\textup{(b)} in Section~\ref{sec:proofs}.

\section{Nonisotropic Marcinkiewicz Projections, Diagonal \texorpdfstring{$L^p$}{Lp}, and Global Fractional Interior}\label{sec:noniso}

Standard Euclidean Littlewood--Paley projections do not intertwine anisotropic dilations $\delta_{2^k} = \diag(2^{ka_1},\dots,2^{ka_d})$, so lifting single-scale frequency decay to global $L^p$ and $L^p \to L^q$ estimates requires projections adapted to the $\delta_{2^k}$-geometry. Crucially, the resulting Marcinkiewicz square-function bound~\eqref{eq:marc-sq} must hold with constants independent of the frequency shell index $\ell \ge 1$ so that single-scale decay in $\ell$ transfers directly to global operators and sums geometrically over $\ell \ge 1$.

\begin{proposition}[Nonisotropic homogeneous space, uniform-in-$\ell$ Marcinkiewicz projections, and global diagonal $L^p$]\label{prop:noniso-lp}
Let $\mathbf{a} = (a_1,\dots,a_d) \in (0,\infty)^d$ be ordered so $0 < a_1 \le \dots \le a_d$, with $Q := \sum_{i=1}^d a_i$ and $\delta_s := \diag(s^{a_1},\dots,s^{a_d})$.
\begin{enumerate}
\item Let $\rho_{\mathbf{a}}(x) > 0$ be the unique positive solution to $|\delta_{\rho_{\mathbf{a}}(x)^{-1}} x| = 1$ \textup{(}with $\rho_{\mathbf{a}}(0) := 0$\textup{)}, and define the projections
\[
\widehat{Q_{k,0} f}(\xi) := \chi_0(|\delta_{2^k}\xi|)\widehat{f}(\xi), \qquad
\widehat{Q_{k,\ell} f}(\xi) := \chi(2^{-\ell}|\delta_{2^k}\xi|)\widehat{f}(\xi) \quad (\ell \ge 1),
\]
writing $P_\ell := Q_{0,\ell}$ at $\mathbf{a} = \mathbf{1}$. Then $(\R^d, \rho_{\mathbf{a}}, dx)$ is a space of homogeneous type obeying $\rho_{\mathbf{a}}(\delta_\lambda x) = \lambda\rho_{\mathbf{a}}(x)$, $|\{\rho_{\mathbf{a}} < r\}| = \omega_d r^Q$, and $\rho_{\mathbf{a}}(x+y) \le 2^{1/a_1}(\rho_{\mathbf{a}}(x) + \rho_{\mathbf{a}}(y))$. The nonisotropic fractional maximal operator
\[
\mathfrak{M}_{\mathbf{a},\nu} f(x) := \sup_{r > 0} r^{\nu - Q} \int_{\{\rho_{\mathbf{a}}(y) < r\}} |f(x - y)|\,dy
\]
maps $L^p(\R^d) \to L^q(\R^d)$ for $1 < p \le q < \infty$ when $\nu = Q(1/p - 1/q)$. Moreover, $(Q_{k,\ell} f) \circ \delta_{2^k} = P_\ell(f \circ \delta_{2^k})$, and for every $1 < p < \infty$,
\begin{equation}\label{eq:marc-sq}
\Big\|\Big(\sum_{k \in \Z} |Q_{k,\ell} f|^2\Big)^{1/2}\Big\|_{L^p(\R^d)}
\;\lesssim_{p,\mathbf{a},\chi}\; \|f\|_{L^p(\R^d)}
\end{equation}
uniformly in $\ell \ge 1$.

\item Let $\Sigma \subset \R^d$ be admissible, $\mathcal{E} \subset (0,\infty)$ be nonempty \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)}, and $p \in (1 + \frac{\beta}{d-1}, \infty]$.
If $0 \in \Omega_\Sigma$, then $\|\mathcal{M}_{\mathcal{E},\mathbf{a},0}^\Sigma\|_{L^p \to L^p} < \infty$ whenever either $\beta < d - 1$ \textup{(}for every $\mathbf{a}$\textup{)}, or $d = 2$ and $\beta = 1$ with $\mathbf{a} \in \mathcal{K}_\Sigma$, or $d = 2$ and $\beta = 1$ with $\Sigma = D_{\mathbf{A}}\Sph^1$ \textup{(}for every $\mathbf{a}$\textup{)}.
Furthermore, decomposing into dyadic-block pieces
\[
M_{k,\nu}^{(\ell)} f(x) := \sup_{s \in \mathcal{E} \cap [2^k,2^{k+1})} s^\nu \big|A_{\delta_s}^\Sigma(Q_{k,\ell} f)(x)\big|
\]
and dyadic frequency pieces $\mathcal{M}_\nu^{(\ell)} f(x) := \sup_{k \in \Z} M_{k,\nu}^{(\ell)} f(x)$, whenever $\beta < d - 1$ and $w = \frac{1}{p} \in [\frac{1}{2}, \frac{d-1}{d-1+\beta})$ we have the explicit decay
\begin{equation}\label{eq:diag-decay}
\|\mathcal{M}_0^{(\ell)}\|_{L^p(\R^d) \to L^p(\R^d)} \;\lesssim_{\eta,p}\; (1+\ell)\, 2^{\ell(E_3(w,w) + \eta)} \qquad (\eta > 0,\; \ell \ge 1).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For part~\textup{(a)}, homogeneity and ball volume follow from monotonicity of $\lambda \mapsto |\delta_{\lambda^{-1}} x|$ and $\det\delta_r = r^Q$. For the quasi-triangle inequality, set $r := 2^{1/a_1}(\rho_{\mathbf{a}}(x) + \rho_{\mathbf{a}}(y))$ (assuming $x, y$ are not both zero); since $0 < a_1 \le \dots \le a_d$, we have $(\rho_{\mathbf{a}}(x)/r)^{a_i} \le 2^{-a_i/a_1} \le \frac{1}{2}$ for every $i$, and similarly for $y$, so $|\delta_{r^{-1}}(x+y)| \le |\delta_{r^{-1}} x| + |\delta_{r^{-1}} y| \le 1$, whence $\rho_{\mathbf{a}}(x+y) \le r$.

By H\"older's inequality against the weak-$(1,1)$ bound for $\mathfrak{M}_{\mathbf{a},0}$ on $(\R^d, \rho_{\mathbf{a}}, dx)$, $\mathfrak{M}_{\mathbf{a},\nu}$ maps $L^p \to L^q$ for $\nu = Q(1/p - 1/q)$, and direct change of variables gives $(Q_{k,\ell} f) \circ \delta_{2^k} = P_\ell(f \circ \delta_{2^k})$.

To establish~\eqref{eq:marc-sq} uniformly in $\ell \ge 1$, observe first that $|\delta_{2^{k_2}}\xi| \ge 2^{(k_2 - k_1)a_1}|\delta_{2^{k_1}}\xi|$ for $k_2 \ge k_1$, so at most $\lceil(2 + a_d)/a_1\rceil + 1$ of the supports $\{\frac{1}{2} \le 2^{-\ell}|\delta_{2^k}\xi| \le 2\}$ overlap at any $\xi \ne 0$, independently of $\ell$. Second, setting $\zeta := 2^{-\ell}\delta_{2^k}\xi$, the chain rule yields for every multi-index $\alpha \in \{0,1\}^d$ the scale- and $\ell$-invariant identity
\[
\xi^\alpha \partial_\xi^\alpha\big(\chi(2^{-\ell}|\delta_{2^k}\xi|)\big)
= \zeta^\alpha \partial_\zeta^\alpha\big(\chi(|\zeta|)\big),
\]
which is uniformly bounded in $(k,\ell,\xi)$. By the Marcinkiewicz multiplier theorem~\cite[Ch.~IV, \S6, Theorem~$6'$]{Stein1970} applied to Rademacher randomizations $\sum_k \epsilon_k Q_{k,\ell}$ and Khintchine's inequality,~\eqref{eq:marc-sq} holds uniformly in $\ell \ge 1$.

For part~\textup{(b)}, assume $0 \in \Omega_\Sigma$ and $p < \infty$, and decompose $\mathcal{M}_0 \le \mathcal{M}_0^{(0)} + \sum_{\ell=1}^\infty \mathcal{M}_0^{(\ell)}$. For $\ell = 0$, the rapid decay $|\check{\chi}_0(w)| \lesssim_N (1 + |w|)^{-N} \lesssim_{\mathbf{a}} (1 + \rho_{\mathbf{a}}(w))^{-(Q+1)}$ (choosing $N > (Q+1)/a_1$) dominates $\mathcal{M}_0^{(0)} f$ pointwise by $C\mathfrak{M}_{\mathbf{a},0} f$, which is bounded on $L^p$ for all $p > 1$.

For $\ell \ge 1$, put $N_\ell := \sup_{k \in \Z} 3 N(\mathcal{E}_{2^k}, 2^{-\ell}) \lesssim_\eta 2^{\ell(\beta + \eta)}$ (Lemma~\ref{lem:metric-equiv}). Combining $\sup_k \le (\sum_k |\cdot|^2)^{1/2}$, $\delta_{2^k}$-scaling, Lemma~\ref{lem:q-ftc}\textup{(b)}, and~\eqref{eq:marc-sq} gives
\[
\|\mathcal{M}_0^{(\ell)}\|_{L^2 \to L^2} \;\lesssim\; 2^{-\ell\frac{d-1}{2}} N_\ell^{1/2} \;\lesssim_\eta\; 2^{\ell\frac{\beta + \eta - (d-1)}{2}},
\]
which already proves~\eqref{eq:diag-decay} at $w = \frac{1}{2}$ (where $E_3(\frac{1}{2},\frac{1}{2}) = \frac{\beta - (d-1)}{2}$).

When $d = 2$ and $\beta = 1$, we replace $L^2$ by a $p > 2$ decay bound. When $\mathbf{a} \in \mathcal{K}_\Sigma$, Proposition~\ref{prop:bilinear-2d}\textup{(c)}~\eqref{eq:2d-L5} combined with $\ell^2 \hookrightarrow \ell^5$ and~\eqref{eq:marc-sq} at $p = 5$ gives $\|\mathcal{M}_0^{(\ell)}\|_{L^5 \to L^5} \lesssim 2^{-\ell/20}$. For $\Sigma = D_{\mathbf{A}}\Sph^1$ and arbitrary $\mathbf{a} \in (0,\infty)^2$, Lee--Lee--Oh~\cite[Theorem~1.3 and Lemma~2.1]{LeeLeeOh2025} combined with~\eqref{eq:marc-sq} at $p = 12$ gives $\|\mathcal{M}_0^{(\ell)}\|_{L^{12} \to L^{12}} \lesssim 2^{-\ell/13}$. Interpolating with $L^2 \to L^2$ (norm $O(1)$) and $L^\infty \to L^\infty$ closes all $p \in (2,\infty)$.

When $\beta < d - 1$, it remains to prove $\|\mathcal{M}_0^{(\ell)}\|_{L^1 \to L^{1,\infty}} \lesssim N_\ell(1+\ell)$, since Marcinkiewicz interpolation with $L^2 \to L^2$ then yields~\eqref{eq:diag-decay} (as $(2w - 1)\beta + (2 - 2w)(-\frac{d-1-\beta}{2}) = E_3(w,w)$) and sums geometrically over $\ell \ge 1$ for $w < \frac{d-1}{d-1+\beta}$.

Perform a Calder\'on--Zygmund decomposition of $f \in L^1(\R^d)$ on $(\R^d, \rho_{\mathbf{a}}, dx)$~\cite[Ch.~I, \S4, Theorem~2]{Stein1993} at height $\lambda_0 := \frac{\lambda}{N_\ell(1+\ell)}$, writing $f = g + \sum_i b_i$ with $\|g\|_{L^\infty} \lesssim \lambda_0$, $\supp b_i \subset B_i = B_{\mathbf{a}}(c_i, 2^{m_i})$, $\int b_i = 0$, and $\sum_i |B_i| \lesssim \lambda_0^{-1}\|f\|_{L^1}$. The good part obeys $|\{\mathcal{M}_0^{(\ell)} g > \lambda/2\}| \lesssim \lambda^{-2} 2^{-\ell(d-1)} N_\ell \lambda_0 \|f\|_{L^1} \lesssim \lambda^{-1}\|f\|_{L^1}$.

For each bad piece $b_i$ outside the dilated ball $B_i^* = B_{\mathbf{a}}(c_i, C_{\mathbf{a}} 2^{m_i})$, apply Lemma~\ref{lem:q-ftc}~\eqref{eq:q-ftc-unif} at $q = 1$, $h = 2^{-\ell}$ to each dyadic scale $k \in \Z$. For small scales $k \le m_i - C_0$, the operator $A_{\delta_s}^\Sigma(Q_{k,\ell} b_i)$ is concentrated within $\rho_{\mathbf{a}}$-distance $O(2^k)$ of $B_i$ up to Schwartz tails, giving $\sum_{k \le m_i - C_0} \|M_{k,0}^{(\ell)} b_i\|_{L^1((B_i^*)^c)} \lesssim N_\ell\|b_i\|_{L^1}$.

For large scales $k > m_i + \lceil \ell/a_1\rceil$, the mean-zero condition $\int b_i = 0$ and the mean value theorem on $\check{\chi}_\ell(\delta_{2^{-k}}(x + \delta_s\omega - y))$ extract the factor $2^\ell \sup_{y \in B_i} |\delta_{2^{-k}}(y - c_i)| \lesssim 2^{\ell - a_1(k - m_i)}$, summing to $\lesssim N_\ell\|b_i\|_{L^1}$. The remaining $\lceil \ell/a_1\rceil + O(1)$ intermediate scales each contribute $\lesssim N_\ell\|b_i\|_{L^1}$ by Lemma~\ref{lem:q-ftc}\textup{(b)}. Summing over $i$ yields $\|\mathcal{M}_0^{(\ell)}(\sum_i b_i)\|_{L^1((\bigcup B_i^*)^c)} \lesssim N_\ell(1+\ell)\|f\|_{L^1}$, completing the weak-$(1,1)$ bound and~\eqref{eq:diag-decay}.
\end{proof}

We now deduce the global fractional interior inclusion directly from Proposition~\ref{prop:noniso-lp}, Proposition~\ref{prop:ttstar}, and Stein's analytic interpolation theorem---making~\eqref{eq:noniso-frac} completely self-contained.

\begin{proposition}[Global fractional interior closure]\label{prop:global-frac}
Let $d \ge 2$, $\Sigma \subset \R^d$ be admissible, and $\mathcal{E} \subset (0,\infty)$ be nonempty \textup{(}$\beta = \beta_{\mathcal{E}}$\textup{)}.
If $0 \in \Omega_\Sigma$ and $\mathbf{a} \in \mathcal{K}_\Sigma$, then $\Int(S(\mathcal{E})) \cup [Q_1, Q_{2,\beta}) \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}}$.
\end{proposition}

\begin{proof}
The diagonal $[Q_1, Q_{2,\beta})$ is Proposition~\ref{prop:noniso-lp}\textup{(b)}. Fix $(u,v) \in \Int(S(\mathcal{E}))$ with $v < u$ (so $1 < p < q < \infty$) and set $\nu := Q(u - v) > 0$.

Decompose $\mathcal{M}_\nu \le \mathcal{M}_\nu^{(0)} + \sum_{\ell=1}^\infty \mathcal{M}_\nu^{(\ell)}$ as in Proposition~\ref{prop:noniso-lp}\textup{(b)}. The $\ell = 0$ piece is dominated pointwise by $C\mathfrak{M}_{\mathbf{a},\nu} f$, which maps $L^p \to L^q$ by Proposition~\ref{prop:noniso-lp}\textup{(a)}.

It therefore suffices to establish geometric decay $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim 2^{-c\ell}$ ($c > 0$). The argument splits at $u = \frac{1}{2}$ and $u + v = 1$ because the direct $\ell^2 \hookrightarrow \ell^p \hookrightarrow \ell^q$ square-function lift works only for $p \ge 2$ ($u \le \frac{1}{2}$); for $u > \frac{1}{2}$, shooting rays from $(1,0)$ keeps $\alpha(u,v)$ constant and avoids square-function loss by using Stein analytic interpolation against $L^2 \to L^{q_1}$ ($u + v < 1$) or the diagonal Calder\'on--Zygmund bound~\eqref{eq:diag-decay} ($u + v \ge 1$).

First, suppose $0 < v < u \le \frac{1}{2}$ (so $2 \le p < q < \infty$), and abbreviate $M_{\mathcal{E}_{2^k}}^{(\ell)} := M_{\mathcal{E}_{2^k}, \delta_\cdot}^{\Sigma, \ell}$ for the single-scale frequency-$\ell$ operator. Because $(u,v) \in \Int(S(\mathcal{E})) \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}$, there exist $(u_1, v_1) \in \Int(S(\mathcal{E}))$, a diagonal point $(u_*, u_*) \in (Q_1, Q_{2,\beta})$ with uniform single-scale decay $\sup_k \|M_{\mathcal{E}_{2^k}}^{(\ell)}\|_{L^{p_*} \to L^{p_*}} \lesssim 2^{-c_*\ell}$ ($u_* = \frac{1}{5}$ in $d = 2$ by~\eqref{eq:2d-L5}, or $u_* = \frac{1}{2}$ in $d \ge 3$ by Lemma~\ref{lem:q-ftc}\textup{(b)}), and $\theta \in (0,1)$ with $(u,v) = (1-\theta)(u_1,v_1) + \theta(u_*,u_*)$.

Interpolating the uniform bound at $(u_1,v_1)$ against $(u_*,u_*)$ gives $\sup_k \|M_{\mathcal{E}_{2^k}}^{(\ell)}\|_{L^p \to L^q} \lesssim 2^{-c\ell}$ with $c = \theta c_* > 0$. Using $\ell^2 \hookrightarrow \ell^p \hookrightarrow \ell^q$ (since $2 \le p < q$), $\delta_{2^k}$-scaling, and~\eqref{eq:marc-sq}, we obtain
\begin{align*}
\|\mathcal{M}_\nu^{(\ell)} f\|_{L^q}
&\le \Big(\sum_{k \in \Z} \|M_{k,\nu}^{(\ell)} f\|_{L^q}^q\Big)^{1/q}
\lesssim 2^{-c\ell} \Big(\sum_{k \in \Z} \|Q_{k,\ell} f\|_{L^p}^p\Big)^{1/p} \\
&\le 2^{-c\ell} \Big\|\Big(\sum_{k \in \Z} |Q_{k,\ell} f|^2\Big)^{1/2}\Big\|_{L^p}
\lesssim 2^{-c\ell} \|f\|_{L^p},
\end{align*}
which sums geometrically over $\ell \ge 1$.

Second, suppose $u > \frac{1}{2}$ and $u + v < 1$. Consider the ray $P(t) = (1,0) + t(u - 1, v)$ for $t \ge 1$. Along this ray, $\alpha(P(t)) \equiv \alpha(u,v)$ is constant and $\Psi_{\mathcal{E}}(P(t)) = 1 + t(\Psi_{\mathcal{E}}(u,v) - 1)$. At $t_1 := \frac{1}{2(1 - u)} > 1$, the point $P(t_1) = (\frac{1}{2}, v_1)$ with $v_1 := \frac{v}{2(1 - u)} < \frac{1}{2}$ satisfies $\Psi_{\mathcal{E}}(\frac{1}{2}, v_1) < 0$. By Proposition~\ref{prop:ttstar}~\eqref{eq:ttstar-strong} with $q_1 = 1/v_1 > 2$, $\ell^2 \hookrightarrow \ell^{q_1}$, and Plancherel's theorem (finite overlap in~\eqref{eq:marc-sq} at $p = 2$), for every $\eta > 0$ we have
\[
\|\mathcal{M}_{Q(\frac{1}{2} - v_1)}^{(\ell)}\|_{L^2 \to L^{q_1}}
\;\lesssim_\eta\; \ell^{1/2}\, 2^{\ell(\Psi_{\mathcal{E}}(\frac{1}{2}, v_1) + \eta v_1)}.
\]
Meanwhile, at $(1,0)$ ($\nu = Q$), Lemma~\ref{lem:q-ftc}\textup{(b)} and $\delta_{2^k}$-scaling yield $\|A_{\delta_s}^\Sigma(Q_{k,\ell} f)\|_{L^\infty} \lesssim 2^\ell \cdot 2^{-kQ}\|f\|_{L^1}$ uniformly in $k \in \Z$, so $\|\mathcal{M}_Q^{(\ell)}\|_{L^1 \to L^\infty} \lesssim 2^\ell$.

To linearize $\mathcal{M}_\nu^{(\ell)}$, fix a countable subset $\widetilde{\mathcal{E}} \subset \mathcal{E}$ containing $\mathcal{E} \cap \{2^k : k \in \Z\}$ that is dense in $\mathcal{E} \cap (2^k, 2^{k+1})$ for every $k \in \Z$. For any $f \in \mathcal{S}(\R^d)$, continuity of $s \mapsto A_{\delta_s}^\Sigma(Q_{k,\ell} f)(x)$ on $[2^k, 2^{k+1})$ and the disjoint partition $(0,\infty) = \bigsqcup_{k \in \Z} [2^k, 2^{k+1})$ give
\[
\mathcal{M}_\nu^{(\ell)} f(x) = \sup_{s \in \widetilde{\mathcal{E}}} s^\nu \big|A_{\delta_s}^\Sigma(Q_{\lfloor \log_2 s\rfloor,\ell} f)(x)\big|.
\]

For any finite $\mathcal{F} \subset \widetilde{\mathcal{E}}$, Borel selector $s : \R^d \to \mathcal{F}$, and measurable sign $\epsilon : \R^d \to \Sph^1$, set $k(x) := \lfloor \log_2 s(x)\rfloor$ and apply Stein's analytic interpolation theorem~\cite[Theorem~1.3.7]{Grafakos2014} to the linear family
\[
T_z^{(\ell)} f(x) := \epsilon(x)\, s(x)^{Q((1 - z) + z(\frac{1}{2} - v_1))}\, A_{\delta_{s(x)}}^\Sigma(Q_{k(x),\ell} f)(x)
\]
on $0 \le \operatorname{Re} z \le 1$ at $z = \theta := 2(1 - u) = 1/t_1 \in (0,1)$. Since $(1 - \theta) + \theta\Psi_{\mathcal{E}}(\frac{1}{2}, v_1) = \Psi_{\mathcal{E}}(u,v) < 0$, taking the supremum over finite $\mathcal{F} \uparrow \widetilde{\mathcal{E}}$ by monotone convergence yields $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim_\eta \ell^{\theta/2} 2^{\ell(\Psi_{\mathcal{E}}(u,v) + \eta v)}$, which decays exponentially for $\eta < -\Psi_{\mathcal{E}}(u,v)/v$.

Third, suppose $u > v$ and $u + v \ge 1$. This forces $u > \frac{1}{2}$ and hence $\beta < d - 1$ (in $d = 2$, $\beta = 1$ has $S(\mathcal{E}) \subset \{u \le \frac{1}{2}\}$). Along the same ray $P(t) = (1,0) + t(u - 1, v)$, at $t_2 := \frac{1}{1 - u + v} > 1$ we hit the diagonal at $P(t_2) = (w,w)$ with $w := \frac{v}{1 - u + v} \in [\frac{1}{2}, 1)$ and $E_3(w,w) = 1 + t_2(E_3(u,v) - 1) < 0$, so $(w,w) \in (Q_1, Q_{2,\beta})$.

Applying the same linearization over $\mathcal{F} \uparrow \widetilde{\mathcal{E}}$ and Stein's analytic interpolation between $(1,0)$ (norm $\lesssim 2^\ell$) and $(w,w)$ (norm~\eqref{eq:diag-decay}) at $z = \theta := 1 - u + v = 1/t_2 \in (0,1)$ gives $(1-\theta) + \theta E_3(w,w) = E_3(u,v) < 0$ and hence $\|\mathcal{M}_\nu^{(\ell)}\|_{L^p \to L^q} \lesssim_\eta (1+\ell)^\theta 2^{\ell(E_3(u,v) + \theta\eta)}$, summing geometrically over $\ell \ge 1$.
\end{proof}
\section{Proof of Theorem~\ref{thm:anisotropic}}\label{sec:proofs}

We prove parts~\textup{(a)}--\textup{(d)} in turn.

\begin{proof}[Proof of Theorem~\ref{thm:anisotropic}\textup{(a)}]
Differentiating $h_\pm(s,\xi) = h_\pm^\Sigma(D_{\mathbf{t}(s)}\xi)$ gives $\partial_s h_\pm(s,\xi) = G_\pm(\eta)$ with $\eta = D_{\mathbf{t}(s)}\xi$ and $G_\pm(\eta) = \langle \nabla h_\pm^\Sigma(\eta), R(s)\eta\rangle$, while $h_-^\Sigma(\eta) = h_+^\Sigma(-\eta)$ yields $G_-(\eta) = G_+(-\eta)$. Writing $\omega := \nabla h_+^\Sigma(\eta) \in \Sigma$ (the boundary point with outward unit normal $\nu_\Sigma(\omega) = \eta/|\eta|$), we have
\[
G_+(\eta) = |\eta|\,\langle R(s)\omega, \nu_\Sigma(\omega)\rangle,
\]
which is strictly positive for all $r_a > 0$ whenever $\Omega_\Sigma$ is coordinate-reflection-symmetric (since convexity forces $\omega_a \nu_{\Sigma,a}(\omega) \ge 0$ for each $a$, not all zero).

The congruence of $\nabla_\xi^2(\partial_s h_\pm(s,\xi))|_{\xi^\perp}$ with $\nabla_\eta^2 G_\pm(\eta)|_{\eta^\perp}$ via $P_{\eta^\perp} D_{\mathbf{t}(s)}$ follows from the chain rule and $\nabla_\eta^2 G_\pm(\eta)\eta = 0$. Differentiating $G_+(\eta) = \langle \nabla h_+^\Sigma(\eta), R\eta\rangle$ twice along any $w \perp \eta$ gives
\[
D^2 G_+(\eta)[w,w] = 2\langle R w, \nabla^2 h_+^\Sigma(\eta) w\rangle + D^3 h_+^\Sigma(\eta)[w,w,R\eta].
\]

Since $h_+^\Sigma$ is $1$-homogeneous, $\nabla^2 h_+^\Sigma$ is $(-1)$-homogeneous, so Euler's identity yields
\[
D^3 h_+^\Sigma(\eta)[w,w,\eta] = -\langle \nabla^2 h_+^\Sigma(\eta) w, w\rangle.
\]
Evaluating at $\eta = \pm e_a$ and $w = e_b$ ($b \ne a$, where $R e_a = r_a e_a$ and $R e_b = r_b e_b$) gives $D^2 G_+(\pm e_a)[e_b, e_b] = (2 r_b - r_a)\partial_b^2 h_+^\Sigma(\pm e_a)$, proving~\eqref{eq:cone-hessian}.

Because $\partial_b^2 h_+^\Sigma(\pm e_a) > 0$, positivity requires $2 r_b - r_a > 0$ for all $a \ne b$, whence $\mathcal{K}_\Sigma \subseteq \mathcal{K}_{\Sph^{d-1}} = \{\mathbf{r} \in (0,\infty)^d : \max_a r_a < 2\min_b r_b\}$. Linearity of $G_+$ in $\mathbf{r}$ makes $\mathcal{K}_\Sigma$ an open convex cone containing $\{(c,\dots,c) : c > 0\}$. For an axis-aligned ellipsoid $\Sigma = D_{\mathbf{A}}\Sph^{d-1}$ ($h_+^\Sigma(\eta) = |D_{\mathbf{A}}\eta|$), setting $\tilde{\eta} = D_{\mathbf{A}}\eta = |\tilde{\eta}|u$ ($|u| = 1$) and $v = P_{u^\perp} D_{\mathbf{A}} w$ yields
\[
D^2 G_+(\eta)[w,w] = |\tilde{\eta}|^{-1}\big(2\langle R v, v\rangle - \langle R u, u\rangle |v|^2\big) \ge |\tilde{\eta}|^{-1}\big(2\min_b r_b - \max_a r_a\big)|v|^2,
\]
proving $\mathcal{K}_{D_{\mathbf{A}}\Sph^{d-1}} = \mathcal{K}_{\Sph^{d-1}}$ and part~\textup{(i)}.

For~\textup{(ii)}, assume $G_+ > 0$ on $\Sph^{d-1}$. Let $m_* := \min_{\eta \in \Sigma_+^\circ} G_+(\eta) > 0$ on the polar body $\Sigma_+^\circ := \{h_+^\Sigma(\eta) = 1\}$, attained at $\eta_* \in \Sigma_+^\circ$. Then $\Phi(\eta) := G_+(\eta) - m_* h_+^\Sigma(\eta) \ge 0$ everywhere and $\Phi(\eta_*) = 0$, so $\nabla_\eta^2\Phi(\eta_*)|_{\eta_*^\perp} \ge 0$ and thus $\nabla_\eta^2 G_+(\eta_*)|_{\eta_*^\perp} \ge m_*\nabla_\eta^2 h_+^\Sigma(\eta_*)|_{\eta_*^\perp} > 0$. By connectedness of $\Sph^{d-1}$, the eigenvalues of $\nabla_\eta^2 G_+(\eta)|_{\eta^\perp}$ remain strictly positive everywhere if and only if the determinant never vanishes.

For~\textup{(iii)}, when $d = 2$ set $\eta(\varphi) = (\cos\varphi, \sin\varphi)$ and $w(\varphi) = (-\sin\varphi, \cos\varphi)$. Writing $H(\varphi) = h_+^\Sigma(\eta(\varphi))$ and $R_\Sigma(\varphi) = H(\varphi) + H''(\varphi) > 0$, we have $D^2 h_+^\Sigma(\eta)[w,w] = R_\Sigma(\varphi)$ and $D^3 h_+^\Sigma(\eta)[w,w,w] = R_\Sigma'(\varphi)$. Writing $R = r_1 I + (r_2 - r_1) e_2 \otimes e_2$ in~\eqref{eq:cone-hessian} gives
\[
D^2 G_+(\eta(\varphi))[w(\varphi), w(\varphi)] = r_1 R_\Sigma(\varphi)\Big(1 + \Big(\frac{r_2}{r_1} - 1\Big) A_\Sigma(\varphi)\Big),
\]
where $A_\Sigma(\varphi) = 2\cos^2\varphi - \sin^2\varphi + \sin\varphi\cos\varphi\,(\log R_\Sigma)'(\varphi)$. Since $A_\Sigma(0) = 2$ and $1 - A_\Sigma(\frac{\pi}{2}) = 2$, we have $M_\pm(\Sigma) \ge 2$ and strict positivity $D^2 G_+(\eta(\varphi))[w(\varphi), w(\varphi)] > 0$ on $\Sph^1$ holds if and only if $1 - M_+(\Sigma)^{-1} < \frac{r_2}{r_1} < \frac{M_-(\Sigma)}{M_-(\Sigma)-1}$; intersecting with $\{G_+(\cdot; \mathbf{r}) > 0 \text{ on } \Sph^1\}$ gives $\mathcal{K}_\Sigma$.

Finally, for the tilted ellipse $\Sigma_Q$, we have $H(\varphi) = \sqrt{1 + \tau\sin(2\varphi)}$ and $R_{\Sigma_Q}(\varphi) = (1-\tau^2)H(\varphi)^{-3}$, so direct maximization gives $M_\pm(\Sigma_Q) = \frac{3 + \sqrt{1-\tau^2}}{2\sqrt{1-\tau^2}}$. Thus strict cone convexity holds for
\[
\frac{r_2}{r_1} \in \Big(\frac{3-\sqrt{1-\tau^2}}{3+\sqrt{1-\tau^2}},\, \frac{3+\sqrt{1-\tau^2}}{3-\sqrt{1-\tau^2}}\Big)
\;\subsetneq\;
\Big(\frac{1-\sqrt{1-\tau^2}}{1+\sqrt{1-\tau^2}},\, \frac{1+\sqrt{1-\tau^2}}{1-\sqrt{1-\tau^2}}\Big)
\]
(the wider shell-nesting sector), giving $\mathcal{K}_{\Sigma_Q} = \{\frac{r_2}{r_1} \in (\frac{2}{3}, \frac{3}{2})\}$ inside nesting $(\frac{1}{4}, 4)$ at $\tau = \frac{4}{5}$.

For the $D_4$-symmetric curve $H(\varphi) = 1 + c\cos(4\varphi)$ with $c \in (0, \frac{1}{15})$ (so $R_\Sigma = 1 - 15c\cos(4\varphi) > 0$), coordinate-reflection symmetry makes the nesting cone all of $(0,\infty)^2$, while $A_\Sigma''(0) = -6 + \frac{480 c}{1 - 15 c} > 0$ for $c > \frac{1}{95}$, forcing $M_\pm(\Sigma) > 2$ and $\mathcal{K}_\Sigma \subsetneq \mathcal{K}_{\Sph^1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anisotropic}\textup{(b)}]
Since $\partial_s h_+(s,\xi) \ge c_0|\xi|$ on $\Sph^{d-1}$, the hypersurfaces $D_{\mathbf{t}(s)}\Sigma$ are strictly nested with uniform separation $\gtrsim |s - s'|$ and uniform curvature along upper-graph caps at $\nabla_\xi h_+(s, e_d)$, so the curved spherical-cap necessity proof of~\cite[Proposition~2.3]{Le2026LA} gives $\overline{\mathcal{T}_{E,\mathbf{t}}^\Sigma} \subset S(E)$ and~\cite[Theorem~1.3(a)]{Le2026LA}.

Proposition~\ref{prop:single-scale} establishes all $d \ge 3$ and $d = 2$ ($u \ge \frac{1}{2}$, including $\beta = 1$ with $\mathbf{t} \in C^\infty$) sufficiency and boundary assertions, while Proposition~\ref{prop:2d-extension}, combined with off-diagonal Marcinkiewicz interpolation~\cite[Theorem~1.4.19]{Grafakos2014} and ray-shooting from $(0,0)$, closes $d = 2$, $u < \frac{1}{2}$. For the sole remaining diagonal case $d = 2$, $\beta = 1$ with $\Sigma = D_{\mathbf{A}}\Sph^1$ and merely Lipschitz $\mathbf{t}$, Lee--Lee--Oh~\cite[Theorem~1.3 and Lemma~2.1]{LeeLeeOh2025} closes $p = 12$ (interpolated with $L^2$ and $L^\infty$ for $[Q_1, Q_{2,1})$ and $(\frac{1}{2},\frac{1}{2})$), completing~\eqref{eq:aniso-local}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anisotropic}\textup{(c)}]
For~\textup{(i)}, consider $\Sigma = \Sph^{d-1}$ and $\mathbf{t}(s) = (s,\dots,s,s^2)$. Near the north pole $(0, s^2)$, the upper hemisphere of $D_{\mathbf{t}(s)}\Sph^{d-1}$ has graph
\[
y_d = s^2 \sqrt{1 - s^{-2}|y'|^2} = s^2 - \frac{1}{2}|y'|^2 + O(|y'|^4),
\]
whose quadratic term $-\frac{1}{2}|y'|^2$ is independent of $s$. Given a subinterval $J = [a_0, a_0 + |J|] \subset [1,2]$ with $\delta \le |J| \le 1$ and a maximal $C\delta$-separated subset $F \subset E \cap J$, define the curved cap around the $a_0$-ellipsoid:
\[
U := \Big\{(y', y_d) : |y'| \le 2 c_2\Big(\frac{\delta}{|J|}\Big)^{1/4},\; \Big|y_d - a_0^2\sqrt{1 - a_0^{-2}|y'|^2}\Big| \le 2\delta\Big\},
\]
which has measure $|U| \sim \delta (\delta/|J|)^{(d-1)/4}$. For each $s \in F$ and each $x = (x', x_d)$ in the dual slab $\Omega_s := \{|x'| \le c_2\delta(\delta/|J|)^{-1/4},\, |x_d - (a_0^2 - s^2)| \le c_2\delta\}$, both the quadratic term $-\frac{1}{2}|y'|^2$ and the $s = a_0$ quartic term $-\frac{1}{8} a_0^{-2}|y'|^4$ cancel, so the Taylor discrepancy obeys $O(|x'||y'| + |x'|^2 + |s - a_0||y'|^4) = O(\delta)$ and hence $A_{\mathbf{t}(s)}^{\Sph^{d-1}} \one_U(x) \gtrsim (\delta/|J|)^{(d-1)/4}$.

Because the slabs $\{\Omega_s\}_{s \in F}$ are pairwise disjoint ($|s^2 - (s')^2| \ge 2|s - s'| \ge 2 C\delta$), testing $\one_U$ gives
\[
\Big(\frac{\delta}{|J|}\Big)^{\frac{d-1}{4}} \Big((\# F)\,\delta \Big(\delta\Big(\frac{\delta}{|J|}\Big)^{-1/4}\Big)^{d-1}\Big)^v \;\lesssim\; \Big(\delta\Big(\frac{\delta}{|J|}\Big)^{\frac{d-1}{4}}\Big)^u,
\]
which rearranges to $(\# F)^v |J|^{-\frac{d-1}{4}(1 - u - v)} \lesssim \delta^{-(\frac{d-1}{4} + \frac{3d+1}{4}v - \frac{d+3}{4}u)}$ and proves~\eqref{eq:parabolic-nec}.

Noting that $\Psi_E^{\mathrm{par}}(u,v) - \Psi_E(u,v) = v[\nu_E^\sharp(\frac{\alpha}{2}) - (\nu_E^\sharp(\alpha) - \frac{\alpha}{2})]$, whenever $\gamma_{\mathrm{qA}}(E) > 0$ the definition $\gamma_{\mathrm{qA}}(E) = \inf\{\alpha \ge 0 : \nu_E^\sharp(\alpha) = \alpha\}$ together with $\nu_E^\sharp(\alpha) \ge \alpha$ on $[0,\infty)$ gives $\frac{1}{2}\gamma_{\mathrm{qA}}(E) < \gamma_{\mathrm{qA}}(E)$ and hence $\nu_E^\sharp(\frac{1}{2}\gamma_{\mathrm{qA}}(E)) > \frac{1}{2}\gamma_{\mathrm{qA}}(E)$ unconditionally. Evaluating at $Q_{4,\gamma_{\mathrm{qA}}} \in S(E)$ (where $\alpha = \gamma_{\mathrm{qA}}(E)$ and $\Psi_E(Q_{4,\gamma_{\mathrm{qA}}}) = 0$) therefore yields
\[
\Psi_E^{\mathrm{par}}(Q_{4,\gamma_{\mathrm{qA}}})
= v\Big[\nu_E^\sharp\!\Big(\frac{\gamma_{\mathrm{qA}}(E)}{2}\Big) - \frac{\gamma_{\mathrm{qA}}(E)}{2}\Big] \;>\; 0,
\]
cutting an open region out of $\Int(S(E))$.

For~\textup{(ii)}, rotate $\R^d$ so $\nu_0 = e_d$, and write $A(s) := \nabla_{\xi'}^2 h_+(s, e_d) > 0$, so $k = \dim\ker A'(a_0) \in \{1,\dots,d-1\}$. Near the contact point $p(s) := \nabla_\xi h_+(s, e_d)$, $D_{\mathbf{t}(s)}\Sigma$ is the graph $y_d = p_d(s) - g_s(y' - p'(s))$ with $g_s(0) = 0$, $\nabla g_s(0) = 0$, $\nabla^2 g_s(0) = A(s)^{-1}$, and $\partial_s\nabla^2 g_s(0)|_{s=a_0} = -B$ where $B := A(a_0)^{-1} A'(a_0) A(a_0)^{-1}$ has $\dim\ker B = k$.

Choose $Q \in O(d-1)$ such that $Q^T B Q = \diag(0,\dots,0, \mu_{k+1},\dots,\mu_{d-1})$. To keep the $s$-variation $|g_s(Q\tilde{z}) - g_{a_0}(Q\tilde{z})| = O(|s - a_0|(\sum_{j > k} \tilde{z}_j^2 + |\tilde{z}|^3) + |s - a_0|^2|\tilde{z}|^2)$ within $O(\delta)$, we balance $|s - a_0| \sim \delta^{1/4}$ with $|\tilde{z}_i| \sim \delta^{1/4}$ along the $k$ null directions and $|\tilde{z}_j| \sim \delta^{3/8}$ along the remaining $d - 1 - k$ nondegenerate directions, yielding a cap-area exponent $e := \frac{1}{4}k + \frac{3}{8}(d - 1 - k) = \frac{3(d-1) - k}{8}$.

On the window $J := [a_0 - c_2\delta^{1/4}, a_0 + c_2\delta^{1/4}] \cap [1,2]$, let $F \subset E_\beta \cap J$ be maximal $C\delta$-separated ($\# F \gtrsim \delta^{-\frac{3}{4}\beta}$ by $\beta$-Ahlfors regularity at $a_0$), and define the anisotropic cap around $p(a_0)$ in coordinates $y' = p'(a_0) + Q\tilde{z}$:
\begin{multline*}
U := \big\{(p'(a_0) + Q\tilde{z},\, p_d(a_0) - g_{a_0}(Q\tilde{z}) + \zeta_d) : \\
|\tilde{z}_i| \le 2 c_2\delta^{1/4}\;(i \le k),\; |\tilde{z}_j| \le 2 c_2\delta^{3/8}\;(j > k),\; |\zeta_d| \le 2\delta\big\},
\end{multline*}
which has measure $|U| \sim \delta^{1+e}$. For each $s \in F$, define the dual-frame slab
\begin{multline*}
\Omega_s := \big\{(p'(a_0) - p'(s) + A(a_0) Q\tilde{x},\, p_d(a_0) - p_d(s) + \eta_d) : \\
|\tilde{x}_i| \le c_2\delta^{3/4}\;(i \le k),\; |\tilde{x}_j| \le c_2\delta^{5/8}\;(j > k),\; |\eta_d| \le c_2\delta\big\}.
\end{multline*}
For $x \in \Omega_s$ and $y \in U$, the linear pairing decouples cleanly via $\nabla^2 g_{a_0}(0) = A(a_0)^{-1}$:
\[
\langle \nabla g_{a_0}(Q\tilde{z}), A(a_0) Q\tilde{x}\rangle = \langle \tilde{z}, \tilde{x}\rangle + O(|\tilde{z}|^2|\tilde{x}|) = O(\delta),
\]
while the $s$-variation of the quadratic form vanishes on the first $k$ coordinates:
\[
|g_s(Q\tilde{z}) - g_{a_0}(Q\tilde{z})| \;\lesssim\; |s - a_0|\Big(\sum_{j > k} \tilde{z}_j^2 + |\tilde{z}|^3\Big) + |s - a_0|^2|\tilde{z}|^2 \;\lesssim\; \delta^{1/4}\cdot\delta^{3/4} + \delta^{1/2}\cdot\delta^{1/2} = O(\delta).
\]

Hence $A_{\mathbf{t}(s)}^\Sigma \one_U(x) \gtrsim \delta^e$ on $\Omega_s$, the slabs $\Omega_s$ are pairwise disjoint because $p_d'(a_0)$ equals $\partial_s h_+(a_0, e_d) > 0$, and $|\Omega_s| \sim \delta^{d - e}$. Testing $\one_U$ yields
\[
\delta^e \big(\delta^{-\frac{3}{4}\beta}\delta^{d-e}\big)^v \;\lesssim\; \delta^{(1+e)u},
\]
proving~\eqref{eq:curved-deg-nec}.

Substituting $Q_{4,\beta} = (\frac{d(d-1)}{d^2+2\beta-1}, \frac{d-1}{d^2+2\beta-1})$ gives $(1+e)u - (d - \frac{3}{4}\beta - e)v - e = \frac{\beta k}{4(d^2 + 2\beta - 1)} > 0$.

For $\Sigma = \Sph^{d-1}$ with $r_1 = r_{\min}$ and $r_d = r_{\max} \ge 2 r_{\min}$, set $\eta_0 := (\cos\theta_0, 0,\dots,0, \sin\theta_0)$ with $\cos^2\theta_0 = \frac{r_d - 2 r_1}{3(r_d - r_1)}$, so that $\langle R\eta_0, \eta_0\rangle = \frac{2}{3}(r_1 + r_d)$. Evaluating $D^2 G_+(\eta_0)[w,w] = 2\langle Rw, w\rangle - \langle R\eta_0, \eta_0\rangle$ gives eigenvalue $0$ along the in-plane tangent vector $(-\sin\theta_0, 0,\dots,0, \cos\theta_0)$ and eigenvalue $2(r_j - \frac{1}{3}(r_1 + r_d))$ along each $e_j$ ($j \notin \{1,d\}$), yielding the exact formula for $k$; setting $\nu_0 := D_{\mathbf{t}(a_0)}^{-1}\eta_0 / |D_{\mathbf{t}(a_0)}^{-1}\eta_0|$ preserves nullity $k$ via the congruence in Part~\textup{(a)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anisotropic}\textup{(d)}]
Order $0 < a_1 \le \dots \le a_d$. In~\textup{(i)}, the global diagonal $L^p$ bounds are Proposition~\ref{prop:noniso-lp}\textup{(b)}. For the universal $\{u_0 = dv_0\}$ Lorentz barrier, choose $N$ scales $t_1 < \dots < t_N$ in $\mathcal{E}$ with ratios $t_{m+1}/t_m \ge C_0(\Sigma,\mathbf{a})$ so the shells $U_m := \delta_{t_m}(\Sigma + B(0, c_1\rho_m))$ are pairwise disjoint. Choosing $\rho_m := c_0 t_{\min}^Q t_m^{-Q}$ gives $|U_m| \sim c_0 t_{\min}^Q$ and forces $s \ge p_0$ on $\sum_{m=1}^N \one_{U_m}$ evaluated on $\delta_{t_m} B(0, c_2\rho_m)$, while choosing $\rho_m := c_0^{1/d} t_{\min}^{Q/d} t_m^{-Q/d}$ with widely separated spatial translates and weights $t_m^{-\nu_0}$ gives equal-height outputs of measure $\sim t_m^Q \rho_m^d$ and forces $r \le q_0$.

To construct the planar Kakeya curve $\Sigma_{\mathrm{par}}$ refuting $L^p(\R^2)$ boundedness for $\mathbf{a} = (1,2)$ and every $p \in [1,\infty)$, note that $\frac{1}{2\sin^3\varphi}$ is the exact radius of curvature of the parabola $y_2 = 1 - y_1^2$ parameterized by outward normal angle $\varphi$, while adding a lower-arc bump $c w_-(\varphi)$ enforces the closure integral $\int_{-\pi}^\pi R_{\mathrm{par}}(\varphi)\sin\varphi\,d\varphi = 0$.

Fix a smooth function $w_+ \in C^\infty(\R/2\pi\Z)$ that is even about $\frac{\pi}{2}$, satisfies $0 \le w_+ \le 1$, equals $1$ on $|\varphi - \frac{\pi}{2}| \le \frac{1}{2}$, and is supported in $\{|\varphi - \frac{\pi}{2}| < \frac{3}{4}\}$. Set $w_-(\varphi) := w_+(-\varphi)$, put
\begin{align*}
R_{\mathrm{par},0}(\varphi) &:= \frac{w_+(\varphi)}{2\sin^3\varphi} + \frac{1}{5} w_-(\varphi) + 2\big(1 - w_+(\varphi) - w_-(\varphi)\big) > 0, \\
c &:= \frac{\int_0^\pi w_+(\varphi)\big(\frac{1}{2\sin^2\varphi} - \frac{1}{5}\sin\varphi\big)\,d\varphi}{\int_0^\pi w_+(\varphi)\sin\varphi\,d\varphi} > 0,
\end{align*}
and define the positive $C^\infty$ radius of curvature $R_{\mathrm{par}}(\varphi) := R_{\mathrm{par},0}(\varphi) + c w_-(\varphi) > 0$. By symmetry about $\varphi = \frac{\pi}{2}$ and the choice of $c$, both closure integrals vanish:
\[
\int_{-\pi}^\pi R_{\mathrm{par}}(\varphi)\cos\varphi\,d\varphi = \int_{-\pi}^\pi R_{\mathrm{par}}(\varphi)\sin\varphi\,d\varphi = 0.
\]

Integrating $\gamma'(\varphi) = (-R_{\mathrm{par}}(\varphi)\sin\varphi, R_{\mathrm{par}}(\varphi)\cos\varphi)$ from $\gamma(\frac{\pi}{2}) = (0,1)$ produces a closed $C^\infty$ strictly convex curve $\Sigma_{\mathrm{par}}$ enclosing the origin (since $1 - y_2(-\frac{\pi}{2}) \ge \int_{-\pi/4}^{\pi/4} 2\cos\varphi\,d\varphi = 2\sqrt{2} > 1$) whose upper arc for $|\varphi - \frac{\pi}{2}| \le \frac{1}{2}$ has radius of curvature $\frac{1}{2\sin^3\varphi}$ and coincides identically with the parabola $y_2 = 1 - y_1^2$ on $|y_1| \le \frac{1}{4}$.

Under the volume-preserving shear $\Phi(z_1, z_2) := (z_1, z_2 + z_1^2)$, for every $x \in \R^2$ and $s \in [1,2]$ the dilated parabolic arc $\{(x_1 + s y_1,\, x_2 + s^2(1 - y_1^2)) : |y_1| \le \frac{1}{4}\}$ maps onto the straight line segment
\[
z_2 = (2 x_1) z_1 + (s^2 + x_2 - x_1^2), \qquad z_1 \in \Big[x_1 - \frac{s}{4},\, x_1 + \frac{s}{4}\Big].
\]

Given any $\varepsilon > 0$, let $K_\varepsilon \subset \R^2$ be an open Besicovitch set of measure $|K_\varepsilon| < \varepsilon$ containing a unit segment of every slope $m \in [-\frac{1}{8}, \frac{1}{8}]$ centered inside $[-\frac{1}{8}, \frac{1}{8}] \times [2, \frac{5}{2}]$ (whose $z_2$-intercept $b(m)$ lies in $[\frac{127}{64}, \frac{161}{64}]$ and whose $z_1$-projection covers $[-\frac{1}{3}, \frac{1}{3}]$).

Test $f_\varepsilon := \one_{\Phi^{-1}(K_\varepsilon)}$, which obeys $\|f_\varepsilon\|_{L^p} < \varepsilon^{1/p}$. For every $x \in [-\frac{1}{16}, \frac{1}{16}] \times [-\frac{1}{4}, \frac{1}{4}]$, we have $2x_1 \in [-\frac{1}{8}, \frac{1}{8}]$ and
\[
s(x) := \sqrt{b(2x_1) - x_2 + x_1^2} \in [1,2],
\]
forcing $\mathcal{M}_{[1,2], (1,2), 0}^{\Sigma_{\mathrm{par}}} f_\varepsilon(x) \gtrsim 1$. Letting $\varepsilon \to 0^+$ refutes $L^p(\R^2)$ boundedness for every $p \in [1,\infty)$.

For part~\textup{(ii)}, Proposition~\ref{prop:global-frac} gives $\Int(S(\mathcal{E})) \cup [Q_1, Q_{2,\beta}) \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}}$. To verify $\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}} \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}$, observe that for any $R > 0$ and $s \in \mathcal{E}_R$, we have $Rs \in \mathcal{E} \cap [R,2R]$ and $A_{\delta_s}^\Sigma(f \circ \delta_R)(x) = (A_{\delta_{Rs}}^\Sigma f)(\delta_R x)$. With $\nu := Q(u - v)$ and $\|g \circ \delta_R\|_{L^r} = R^{-Q/r}\|g\|_{L^r}$, this yields
\[
\sup_{R > 0} \|M_{\mathcal{E}_R, \delta_\cdot}^\Sigma\|_{L^{1/u} \to L^{1/v}}
\;\le\; \max(1, 2^{-Q(u-v)})\, \|\mathcal{M}_{\mathcal{E},\mathbf{a}, Q(u-v)}^\Sigma\|_{L^{1/u} \to L^{1/v}},
\]
giving $\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{frac}} \subset \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}$.

Conversely, let $(u,v) \in \mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}} \setminus \{(0,0)\}$ and denote its finite uniform norm by
\[
M := \sup_{R > 0} \|M_{\mathcal{E}_R, \delta_\cdot}^\Sigma\|_{L^{1/u} \to L^{1/v}} < \infty.
\]
The curved spherical-cap lower bound of~\cite[Proposition~2.3 and Theorem~1.3(a)]{Le2026LA} applied to the fixed smooth curve $\mathbf{t}(s) = \delta_s\mathbf{1}$ on $[1,2]$ (whose constants are independent of $R$ and $\delta$) gives $v > 0$, $v \le u \le dv$, and
\[
\delta^{v\nu_{\mathrm{crit}}(u,v)} \big(\Lambda_\delta^{(\mathcal{E}_R)}(\alpha(u,v))\big)^v
+ \delta^{d - 1 + v - du} N(\mathcal{E}_R, \delta)^v
\;\lesssim_{d,\Sigma,\mathbf{a},u,v}\; M
\]
uniformly in $R > 0$ and $\delta \in (0,1]$. Taking $\sup_{R > 0}$ before $\limsup_{\delta \to 0^+}$ and invoking Lemma~\ref{lem:metric-equiv}~\eqref{eq:metric-equiv} yield $\Psi_{\mathcal{E}}(u,v) \le 0$ and $(u,v) \in \mathcal{Q}(\beta_{\mathcal{E}}, \beta_{\mathcal{E}})$, so $\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}} \subset S(\mathcal{E})$ and hence $\overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sigma,\mathrm{unif}}} \subset S(\mathcal{E})$.

Since $\overline{\Int(S(\mathcal{E}))} = S(\mathcal{E})$ by~\cite[Lemma~2.2]{Le2026LA}, this proves~\eqref{eq:noniso-frac}. Finally, because $\mathbf{t}(s) = \delta_s\mathbf{1} \in C^\infty([1,2]; (0,\infty)^d)$ is independent of $R$ with log-slope $\mathbf{r}(s) = s^{-1}\mathbf{a} \in [\frac{1}{2}, 1]\mathbf{a} \subset \mathcal{K}_\Sigma$, all single-scale endpoint bounds of Part~\textup{(b)} hold uniformly across $\mathcal{E}_R$.

Finally, for~\textup{(iii)}, suppose $\langle D_{\mathbf{a}}\omega, \nu_\Sigma(\omega)\rangle > 0$ on $\Sigma$ while $\mathbf{a} \notin \mathcal{K}_\Sigma$. Fix any $R > 0$, $\delta \in (0,1]$, and length-$\delta^{1/4}$ subinterval $J \subset [1,2]$ with $\mathcal{E}_R \cap J \ne \emptyset$. Subdividing $J$ into $\lceil c_2^{-1}\rceil$ subintervals of length at most $c_2\delta^{1/4}$ and pigeonholing produce a subinterval $J' \subset J$ obeying $N(\mathcal{E}_R \cap J', \delta) \ge \lceil c_2^{-1}\rceil^{-1} N(\mathcal{E}_R \cap J, \delta)$.

Set $a_0 := \inf(\mathcal{E}_R \cap J')$ and let $F \subset \mathcal{E}_R \cap J'$ be a maximal $C\delta$-separated subset (so $\# F \gtrsim_{C, c_2} N(\mathcal{E}_R \cap J, \delta)$). Applying the dual-frame cap construction of Part~\textup{(c)(ii)} at $a_0$ (with $F$ in place of the Ahlfors-regular subset) and taking $\sup_{R > 0, |J| = \delta^{1/4}}$ before $\limsup_{\delta \to 0^+}$ yield~\eqref{eq:curved-deg-nec} at $\beta = \beta_{1/4}(\mathcal{E})$.

Evaluating~\eqref{eq:curved-deg-nec} at $Q_{4,\gamma_{\mathrm{qA}}(\mathcal{E})} \in S(\mathcal{E})$ gives the strict excess
\[
\frac{3(d-1)\big(\beta_{1/4}(\mathcal{E}) - \gamma_{\mathrm{qA}}(\mathcal{E})\big) + k\gamma_{\mathrm{qA}}(\mathcal{E})}{4\big(d^2 + 2\gamma_{\mathrm{qA}}(\mathcal{E}) - 1\big)} \;>\; 0
\]
whenever $\beta_{1/4}(\mathcal{E}) > (1 - \frac{k}{3(d-1)})\gamma_{\mathrm{qA}}(\mathcal{E})$.

To deduce the $\beta_{\mathcal{E}}$-threshold without Ahlfors regularity, cover $[1,2]$ by $\lceil \delta^{-1/4}\rceil$ subintervals of length $\delta^{1/4}$ to obtain
\[
\sup_{R > 0} N(\mathcal{E}_R, \delta) \;\le\; \lceil \delta^{-1/4}\rceil \sup_{R > 0,\, |J| = \delta^{1/4}} N(\mathcal{E}_R \cap J, \delta).
\]
Taking $\limsup_{\delta \to 0^+}$ via Lemma~\ref{lem:metric-equiv} yields $\beta_{\mathcal{E}} \le \frac{1}{4} + \frac{3}{4}\beta_{1/4}(\mathcal{E})$, i.e.\ $\beta_{1/4}(\mathcal{E}) \ge \frac{4\beta_{\mathcal{E}} - 1}{3}$. Consequently $\beta_{1/4}(\mathcal{E}) > (1 - \frac{k}{3(d-1)})\gamma_{\mathrm{qA}}(\mathcal{E})$ holds whenever $\beta_{\mathcal{E}} > \frac{1}{4} + (\frac{3}{4} - \frac{k}{4(d-1)})\gamma_{\mathrm{qA}}(\mathcal{E})$, and in particular whenever $\beta_{\mathcal{E}} = 1$ (since $\gamma_{\mathrm{qA}}(\mathcal{E}) \le 1$ and $k \ge 1$).

Lastly, when $\Sigma = \Sph^{d-1}$ and $\mathbf{a} = c(1,\dots,1,2)$ ($c > 0$), reparameterize by $\tilde{s} := s^c$ and set $\widetilde{\mathcal{E}} := \{s^c : s \in \mathcal{E}\}$. Since $d_\times(\tilde{s}, \tilde{t}) = c\,d_\times(s,t)$, covering-number rescaling gives $\Lambda_{\delta,\times}^{(\widetilde{\mathcal{E}})}(\alpha) \sim_{c,\alpha} \Lambda_{\delta,\times}^{(\mathcal{E})}(\alpha)$ and hence $\nu_{\widetilde{\mathcal{E}}}^\sharp = \nu_{\mathcal{E}}^\sharp$ identically (preserving $S(\mathcal{E})$ and $\gamma_{\mathrm{qA}}(\mathcal{E})$).

For any $\tilde{R} > 0$, write $R_0 := \tilde{R}^{1/c}$ and cover $[R_0, 2^{1/c} R_0]$ by $K_c := \lceil 1/c\rceil$ dyadic blocks $[2^m R_0, 2^{m+1} R_0]$ ($0 \le m < K_c$). On the $m$-th block, $\mathbf{t}_{\mathrm{par}}(\tilde{s}) := (\tilde{s},\dots,\tilde{s},\tilde{s}^2) = \delta_{2^m}\delta_s\mathbf{1}$ for $s = 2^{-m}\tilde{s}^{1/c} \in \mathcal{E}_{2^m R_0}$, so $\delta_{2^m}$-rescaling yields
\[
\sup_{\tilde{R} > 0} \|M_{\widetilde{\mathcal{E}}_{\tilde{R}}, \mathbf{t}_{\mathrm{par}}}^{\Sph^{d-1}}\|_{L^{1/u} \to L^{1/v}}
\;\lesssim_{c,d,u,v}\; \sup_{R > 0} \|M_{\mathcal{E}_R, \delta_\cdot}^{\Sph^{d-1}}\|_{L^{1/u} \to L^{1/v}}.
\]
Applying the parabolic cap lower bound of Part~\textup{(c)(i)} uniformly over $\tilde{R} > 0$, taking $\sup_{\tilde{R} > 0}$ before $\limsup_{\delta \to 0^+}$ via Lemma~\ref{lem:metric-equiv}, and using $\nu_{\widetilde{\mathcal{E}}}^\sharp = \nu_{\mathcal{E}}^\sharp$ yield $\Psi_{\mathcal{E}}^{\mathrm{par}}(u,v) \le 0$ for all $(u,v) \in \overline{\mathcal{T}_{\mathcal{E},\mathbf{a}}^{\Sph^{d-1},\mathrm{unif}}} \cap H_+$, strictly excluding $Q_{4,\gamma_{\mathrm{qA}}(\mathcal{E})} \in S(\mathcal{E})$ whenever $\gamma_{\mathrm{qA}}(\mathcal{E}) > 0$.
\end{proof}

\section*{Verification and Acknowledgments}
The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject.

\end{document}